\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{fancyhdr}

\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\usepackage{orcidlink}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pt}{\mathbf{1}_{\mathbb P}}

\newcommand{\limE}{\limsup_{\substack{N\to\infty\\2\mid N}}\ \sup_{I\in\mathscrI_N}}
\newcommand{\limL}{\liminf_{\substack{N\to\infty\\2\mid N}}\ \inf_{I\in\mathscrI_N}}
\newcommand{\mathscrI}{\mathcal L}

\numberwithin{equation}{section}
\title{Theorem $(1+1.5983)$ on the Goldbach Conjecture\\in Logarithmic Intervals}
\hypersetup{pdftitle={Theorem (1 + 1.5983) on the Goldbach Conjecture in Logarithmic Intervals},pdfauthor={Muhamad Wakid},pdfsubject={Analytic number theory},pdfkeywords={Goldbach problem, almost primes, linear sieve, Poisson summation, hyper-Kloosterman sums}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{December 2026}

\begin{document}
\maketitle
\thispagestyle{fancy}

\begin{abstract}
Fix $A>0$. For every sufficiently large even integer $N$ and every
interval $I\subset[0,1]$ of length at least $(\log N)^{-A}$, we give
a lower bound of order $|I|\mathfrak S(N)N/(\log N)^2$ for the
number of distinct primes $p$ with $p/N\in I$ for which $N-p$ is
either a prime greater than $N^{.055}$ or a product $rq$ of primes
with $N^{.055}<r<q$ and $r\le q^{.5983}$. Here $\mathfrak S(N)$
is the Goldbach singular series. The interval may meet either endpoint.

We assign signed weights to sets of prime divisors of $N-p$. A marked
prime of logarithmic size greater than $1/3$ introduces a correction
supported on products of three primes. We separate the rough factors
and use a twisted correlation of hyper-Kloosterman sums after Poisson
summation. This gives a total level of $.530$ for a nonnegative
approximation to the correction. A two-dimensional upper sieve controls
the error in separating the least remaining prime. The finite part of the
proof uses rational upper and lower bounds for the sieve integrals.
\end{abstract}

{\small\noindent\textit{2026 MSC.} Primary 11P32. Secondary 11N35, 11N36, 11L05.\par
\par}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{Introduction}\label{intro}
Suppose that $N=p+rq$, where $p,r,q$ are primes and $r<q$. The
inequality $r\le q^b$ is equivalent to $r\le (N-p)^{b/(1+b)}$.
As $b$ decreases, more of the products $rq$ near the square root
have to be removed from a lower bound for the sifted sequence.
The cost of removing such a product depends on the weight already
assigned to its smaller prime factor.

Chen \cite[Theorem~I]{Chen} proved that every sufficiently large even
integer is the sum of a prime and an integer with at most two prime
factors. Li and Liu \cite[(1.6)]{LL} parametrized the restriction on
the smaller prime factor.

Liu \cite{L0,G,L} studies this problem with $p/N$ restricted to
intervals of logarithmic length. In \cite[Theorem~1.1]{L} the exponent of $q$ is
$.641782$. We keep the same intervals and use the weight of the
smaller prime in both the signed sum and the subtraction of the
excluded pairs. This leads to a distribution problem for one
particular three-prime sum.

For a fixed even target, the author's earlier papers on binary Goldbach
study a signed Poisson expansion. Paper~III \cite{WIII} treats sparse
sets of frequencies and signed intervals. Paper~IV \cite{WIV} groups
the frequencies according to the position of an inverse residue on
the circle.

\subsection{Main result}
Fix $A_*>0$. Let $N$ be even, $L=\log N$, and $0<b<1$. Write
\begin{equation}
 \mathscrI_N=\{ I\subset[0,1]\colon I\text{ is an interval},\
                  \delta_I=|I|\ge L^{-A_*}\}.
\end{equation}
Let $D_b(N,I)$ count primes $p<N$ with $p/N\in I$ such that $N-p$ is
either a prime above $N^{.055}$ or a product of two primes $rq$ with
\begin{equation}
    N^{.055}<r<q,\qquad r\le q^b .
\end{equation}
Put $\alpha=1+b$ and define
\begin{equation}
 H_N=\frac{\mathfrak S(N)N}{2\log^2N},\qquad
 \mathfrak S(N)=2\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
       \prod_{\substack{\ell>2\\\ell\mid N}}\frac{\ell-1}{\ell-2}.
\end{equation}
Both products are over primes. For the Euler factors of the singular series,
see Hardy and Littlewood \cite[p.~32, (4.11)--(4.12)]{HL}. In the notation $(1+\alpha)$ for the
restricted Goldbach problem the choice $b=.5983$ corresponds to
$\alpha=1.5983$.

\begin{theorem}\label{thm:main}
For each fixed $A_*>0$, uniformly over the intervals above,
\begin{equation}\label{eq:goal}
   \limL \frac{D_{.5983}(N,I)}{\delta_I H_N}>.000186 .
\end{equation}
\end{theorem}

The same quotient with $b=.59828$ has lower limit greater than
$.000014$. Keeping the initial estimates on all the small marks
and omitting the sixth saving in the upper sieve gives a lower
limit greater than $.00133$ for $b=.5997$.

Theorem~\ref{thm:main} allows $N-p$ to be composite. No averaging
over even targets occurs in the proof. We use the distribution
estimates of Dai and Li \cite{DL} and Liu \cite{L0,G,L}, as specified
in Section~\ref{sec:up-audit} and Appendix~\ref{level}.
The rational weights and the programs for the finite inequalities
are supplied in the accompanying verification files.

\subsection{An upper bound for products of primes}
Write $I$ with endpoints $\alpha_I,\beta_I$. Fix a nondecreasing
smooth function $\xi$ on $\mathbb R$ equal to zero on $(-\infty,1]$
and one on $[2,\infty)$. As in \cite[Section 4]{L0}, put
\begin{equation}\label{eq:loc}
 B_I=A_*+6,\qquad \varepsilon=L^{-B_I},\qquad
 w(u)=\xi\big((u-\alpha_I)/\varepsilon\big)
       \xi\big((\beta_I-u)/\varepsilon\big).
\end{equation}
We suppress the dependence of $w$ on $I,N$. We have $0\le w\le\mathbf1_I$,
total variation at most two, and
\begin{equation}\label{eq:massw}
 I_w=\int_0^1w(u)\,du=\delta_I(1+O(L^{-6})),\qquad
 \|w^{(j)}\|_\infty\ll_j L^{jB_I}.
\end{equation}
The two boundary strips cost at most $O(N\varepsilon+1)=o(\delta_I H_N)$
in any count with bounded multiplicities. We use the smooth weight
directly in all sieve polynomials. All comparisons use $I_w H_N$ as unit. For a complete product of $k$ primes take a nonnegative bounded function $F$ constant on a fixed finite polyhedral subdivision. Write $F_-(t)=\lim_{\lambda\uparrow1}F(\lambda t)$ on the ordered simplex $\sum t_i=1$, evaluating the limit from $0<\lambda<1$. Use the estimate
\begin{equation}\label{upp}
 \limE \frac{\sum_{p+m=N} w(p/N) F(t_1,\ldots,t_k)}{I_w H_N}
 \le K\int_{\substack{.055<t_1<\dots<t_k\\ \sum t_i=1}}
 F_-(t)\frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\end{equation}
Here $p$ is prime and $m$ runs through the indicated products once, with all factors above $N^{.055}$ and $t_i=\log p_i/\log N$. We only need fixed polyhedral cells for $2\le k\le18$. Use the rule of \cite[Sections 4.3 and 7]{L} with coefficient $K_{\rm act}$ or its indicated refinements. Its distribution estimate is independent of the angular weight. As in \cite[Lemma 4.3 and Sections 5, 6 and 16]{L0}, majorize each positive cell smoothly, include permutations and divide by $k!$, then let the boundary strips shrink. With the prime variable weighted by $w$, the ordinary main integral has factor $I_w$. The limiting sieve comparison gives \eqref{upp} with any certified upper bound for the coefficient of this rule. On the support of $w$, $\log m/\log N=1+O_{A_*}(\log L/L)$. Nonconstant walls have strips of vanishing measure on the simplex. A wall containing the whole simplex must be decided by the inward trace, since $m<N$. In particular one cannot use arbitrary boundary values of $F$ on such a wall. The bands and ratio restrictions below have only proper walls there. Squares of primes above $N^{.055}$ affect at most $O(N^{1-.055})$ integers.
\subsection{A signed weight on the prime divisors}
Keep this smooth trim.
Put $a=1/18$. At a fixed contraction $\kappa<1$ close to one,
keep $m=N-p$ with no prime factor below $N^{\kappa a}$.
Use labels $3\le j\le17$ on $[j/54,(j+1)/54)$ and
$144\le i\le184$ on $[i/432,(i+1)/432)$, multiplying every
endpoint by $\kappa$. The coordinate of a prime $d$ is
$\log d/\log N$. For each selection $J$ of distinct marked prime
divisors of $m$, write $\lambda(J)$ for its sorted label list. Define
\begin{equation}
 Y(m)=\sum_J (-1)^{|J|}y_{\lambda(J)} .
\end{equation}
Set $Y(m)=0$ outside the sifted set.
The file \texttt{revised.txt} specifies $10^9 y_\lambda$ followed by
the labels. Missing lists have zero weight and $y_{\emptyset}=1$.
There are 527 lists with only low labels, including the empty list. The 144
remaining lists contain one high label each. All amplitudes lie in
$[0,1]$. Repeated labels have their physical multiplicities.
We used linear programming to choose the weights. Only the fixed rational
values enter the proof, which does not require optimality.

Let $S$ be a lower bound for the signed sum in units $I_wH_N$ after
the limits described below. Denote by $U$ the mass of $[Y]_+$ on the ordered
simplexes of at least three primes, and by $P_b$ the corresponding
mass of $Y$ on pairs failing the ratio test. Use the limiting
measure $dt_1\cdots dt_{k-1}/\prod_{i=1}^k t_i$ with
$\sum t_i=1$, $a\le t_1\le\cdots\le t_k$. Then
\begin{equation}\label{eq:master}
       \limL D_b(N,I)/(\delta_I H_N)\ge S-K(U+P_b).
\end{equation}
Indeed a prime $m$ has weight one on the trim, and a pair has at most
one marked factor since $m\ge N L^{-B_I}> N^{2\kappa(185/432)}$. Its weight lies between zero
and one. Remove the two unwanted nonnegative weights by the
complete-product upper bound in \eqref{upp}. This bound holds for
the finite polyhedral cells here. Large prime squares cost $o(\delta_I H_N)$.
For $\kappa>.99$ sufficiently close to one, at most 18 prime factors
are possible. At rank 18 the simplex mass is $O((1-\kappa)^{17})$
by translation of the lower bounds. Other moving faces have zero
limiting measure. Take the residual limits, remove the contraction
and use $I_w/\delta_I\to1$ uniformly.
Throughout, $N$ is fixed in each distribution estimate. There is
no average over the target.

We use $K=6.44284$ from Section~\ref{sec:up-audit} at the original subdivision,
or $K_0=6.44564$ by omitting the sixth saving. Both give the
fallback $-66$ for odd terms by Appendix~\ref{sec:ldetail}, since every list
has endpoint sum at most $240/432$ and $18K_0(71/125)<66$.
For a positive term zero is always available. The extra comparison
at $1.5997$ uses only $K_0$.

\subsection{The three-prime correction}
The high singleton correction enters with a positive cost in an
upper estimate, which is then subtracted. The change of level in
Section~\ref{sec:betterT3} reduces this cost by $.01862413617809$
in the directed calculation. With level $1/2$ on that correction,
the same comparison is negative even for $b=.6$.
The gain is local to this term. In particular the argument does
not upgrade a distribution theorem for arbitrary prime inputs.

\paragraph{Outline of the paper.}
In Section~\ref{sec:highswitch} we separate the terms introduced by a
marked prime of size greater than $N^{1/3}$ before contraction.
Section~\ref{sec:continuation} describes the possible assignments of the
remaining primes to the modulus factors. Section~\ref{sec:betterT3}
gives the distribution estimate for the three-prime term.
In Section~\ref{sec:lowgain} we expose the least remaining prime
for two of the lower ranks. Section~\ref{sec:numbers} evaluates the
terms in \eqref{eq:master}, and Section~\ref{sec:up-audit} proves the
upper estimate used in \eqref{upp} and completes the proof.
The residual sieve and the finite integrations are given in
Appendices~\ref{level}--\ref{sec:udetail}.
\subsection{Uniformity in the position of the interval}\label{sec:uniform}
Write $v(t)=\log(t)/L$. The same arguments apply to $w(1-u)$ by
reflection of $I$. In particular, if $w(t/N)>0$ then $t,N-t\ge N L^{-B_I}$.
Write $\epsilon_N=B_I\log L/L$. Both $v(t)$ and $v(N-t)$ lie
in $[1-\epsilon_N,1)$ on the trim. For a product dyad of scale
$X$ meeting this support, $NL^{-B_I}\ll X\ll N$. Thus
$N\le X^{1+\kappa'}$ for every fixed $\kappa'>0$ and all sufficiently
large $N$. In \cite[Proposition 7.1]{DL} take $d=1$, $a_1=N$,
choosing $\kappa'$ after the fixed length margins. Conversion from
base $N$ to base $X$ changes bounded exponents by
$O_{B_I}(\log L/L)$. Also $X^{1/(\log\log X)^3}\le Z=N^{2/(\log L)^3}$ eventually.
All discrepancy bounds with arbitrary logarithmic savings are used
at an absolute accuracy $O(NL^{-D_1})$ with $D_1>A_*+3$. We choose
the mesh exponent $B$ large enough for this accuracy on the discarded
sets \emph{before} separating the remaining boxes. Only afterwards
do we choose the logarithmic savings in the separated sums, which
absorb the number of boxes and the Mellin costs.
Every fixed power saving also suffices since $\mathfrak S(N)\gg1$.
When $p$ is prime the exceptional case $p\mid N$ costs $O(L)$ in
the original counts, and otherwise $(N-p,N)=1$.

\begin{lemma}\label{lem:slot}
Fix $0<c<1$ and a bounded number of indexed primes, each at least $N^c$.
Let $F$ be a bounded function of their exponents on a fixed finite
polyhedral subdivision, continuous up to each face from the interior
of its cell. Then
\begin{equation}\label{eq:slot}
 \sum_{p_1,\ldots,p_k} w(p_1\cdots p_k/N)F(v(p_1),\ldots,v(p_k))
 =\frac{I_w N}{L}\left(
 \int_{\substack{\sum u_i=1\\u_i\ge c}}
 F_-(u)\frac{du_1\cdots du_{k-1}}{\prod_i u_i}+o(1)\right)
\end{equation}
uniformly in $I$. One may impose distinctness, or use the angular
shares $v(p_i)/v(p_1\cdots p_k)$ in a continuous factor.
\end{lemma}
\begin{proof}
Fix all but the last prime, writing $d$ for their product and
$y=N/d$. On the relevant range $y\ge N^{c/2}$, partial summation
with the prime number theorem \cite[p.~2]{Vau} and the bounded variation of $w$ gives
for each fixed $M$
\begin{equation}
 \sum_p w(p/y)
 =y\int_0^1\frac{w(u)}{\log(yu)}\,du+O_{M,c}(yL^{-M})
 =\frac{I_w y}{L(1-v(d))}
   \big(1+O_{B_I,c}(\log L/L)\big)+O_{M,c}(yL^{-M}).
\end{equation}
The integral is restricted to the support of $w$. Here $M>A_*+2$
suffices because the remaining reciprocal prime sums are bounded.
On the support, $v(p)=1-v(d)+O(\epsilon_N)$. Proper walls can
therefore first be enlarged to fixed strips and charged by the
same estimate and Mertens' formula \cite[p.~52, (13)]{Mer} before letting the widths tend
to zero. All these errors are relative to $I_w N/L$.
On a face containing the simplex use the side $\sum v(p_i)<1$.
Uniform continuity off the strips handles the continuous factors.
For $k=1$ the integral means the value at $1$ from below.
Repeated primes cost $O_c(N^{1-c+o(1)})$ by summing
multiples of squares. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:roughmass}
Let $G(t)$ be bounded in absolute value by a fixed multiple of
the number of factorizations $t=uv$ into two integers free of
primes $\le N^c$, with $N^{1/2-2\eta}/2\le u\le2N^{1/2+2\eta}$,
where $0<\eta<10^{-3}$. Uniformly in the interval and $\eta$,
\begin{equation}\label{eq:roughmass}
 \sum_t w(t/N)|G(t)|\ll_{A_*,c}(\eta+L^{-1})I_w N/L ,
\end{equation}
where the implied constant includes the fixed multiple.
\end{lemma}
\begin{proof}
For $u$ in this range, let $Y=N/u$. Uniformly in
$0<\eta<10^{-3}$ one has $Y\ge N^{.49}$ for large $N$. The
admissible $v$ with $uv/N\in I$ and $w(uv/N)\ne0$ are contained
in $YI\cap[YL^{-B_I},Y]$. For rough
$v>1$ (automatic on the support), write $v=dp$ with $p>N^c$ prime and $d$ rough. Then
$d\le YN^{-c}$ and we can count $p$ in $YI/d$, of length
$|I|Y/d\ge L^{-A_*}N^c$. By the prime number theorem with an
arbitrary logarithmic error at both endpoints (or by
Brun--Titchmarsh \cite[Theorem~2]{MV}), the number of such primes is
$\ll_{A_*,c}|I|Y/(dL)$. The sum of $1/d$ over rough $d\le N$ is
$O_c(1)$ by the Euler product. Thus the inner bound is
$O_{A_*,c}(|I|Y/L)$. The same proof with the full interval gives
$O_c(U/L)$ rough integers in each dyad $[U,2U]$ meeting this range, and there are $O(1+\eta L)$ such dyads.
Consequently $\sum_u 1/u\ll_c\eta+L^{-1}$ on the indicated
rough range, proving \eqref{eq:roughmass} by \eqref{eq:massw}.
\end{proof}

\section{A truncated divisor sum for the large marked prime}
\label{sec:highswitch}

Take a list with one large marked prime. Its right endpoint $x$
before contraction satisfies
\begin{equation}
                    1/3<x<3/7 .
\end{equation}
The proof does not require the restriction $T\le1-x$.
The bilinear estimate and residual linear sieve are set out in
Appendix~\ref{level}.
Use the weight \eqref{eq:loc} and write $v(d)=\log d/L$.
The signed densities below are per unit of the mark measure
$\prod_i du_i/u_i$ in units of $I_w H_N$, with
$H_N=\mathfrak S(N)N/(2L^2)$. The prime input will be denoted by $t$,
so that the marks divide $N-t$.

\subsection{Upper and lower coefficients}
Let the marked endpoints before contraction be
$e_1=x\ge e_2\ge\cdots\ge e_n\ge a$, with $a>.055$, and put
$m=\sum_i e_i$. For a prefix of length $j$ put
$b=\sum_{i=2}^j e_i\le1/8$ and let $z=e_{j+1}$ if $j<n$, $z=a$
otherwise. Use either of
\begin{equation}
 T=1/2+b,\qquad T=5/8-3z/8\quad(z\le1/7),
\end{equation}
requiring $T>m$ and $\sum_{k<i}e_k+2e_i\le T$ for each $i>j$.
For $R=T-m$ let $U_1,L_1$ be the upper and lower coefficients
$4\bar F(R/a)/a$, $4\bar f(R/a)/a$, respectively, with $U_1=4/R$
for $R\le3a$ and $L_1=0$ for $R\le2a$.
Use $U_0,L_0$ at $R_0=1/2-m$ with the same conventions, defining
$L_0=0$ also for $R_0\le0$ and using $U_0$ only if $R_0>0$.
Write
\begin{equation}
 \begin{split}
 \Delta&=3x-1,\quad
 B_3=\frac{\Delta^2}{6}\left(27+
 \frac{3\Delta^2/4+\Delta^3/5}{x^2(1-2x)}\right),\qquad
 B_5=\frac{[10x-4]_+^4}{46080(1-2x)^5},\\
 l&=\max(2/3-x,3x-1),\qquad
 g=\frac{71(x-l)^2}{375(1-3l)}
       \left(\frac1{l(1-x-l)}+\frac2{x(1-2x)}\right).
 \end{split}
\end{equation}
Any replacement $g$ majorizing the integral in \eqref{hs:g} below
is admissible. In particular the two-chord expression below with
this new $l$ can be used for $x\le.4$.

\begin{proposition}\label{prop:large}
For a negative (odd-rank) term use the negative of the following
upper coefficient whenever $m<1/2$.
\begin{equation}\label{hs:upper}
 U_1+B_3(U_0-U_1)+g(U_1-L_1)+B_5U_1.
\end{equation}
For a positive (even-rank) term with $R>2a$ use the lower coefficient
\begin{equation}\label{hs:lower}
 L_1-B_3(L_1-L_0)-g(U_1-L_1)-B_5(U_0-L_1).
\end{equation}
Omit the last term when $B_5=0$. For the additional levels of
Section~\ref{sec:continuation} impose $m<1/2$ whenever $B_5>0$.
\end{proposition}

For the two prefix levels, if $B_5>0$ and $R>2a$, necessarily
$m<1/2$. Indeed, for $T=1/2+b$ one has $R\le1/2-x<.1$, while
the other option has $T-2a\le5/8-19a/8<1/2$.
At even rank zero is always available. At odd rank the original
complete-product fallback remains available, in particular when
$m\ge1/2$. The same multiplicity divisions as in Appendix A apply.

\subsection{The length conditions}
For a short input
of exponent $\nu$ in a fixed compact subinterval of $(0,1/2)$,
with divisor-bounded coefficients supported on integers
with least prime factor exceeding $Z=N^{2/(\log L)^3}$ and satisfying
Siegel--Walfisz for nonprincipal primitive characters of logarithmic
conductor, take any complementary divisor-bounded coefficient.
Both inputs are independent of the modulus. In the four-group
convolution $Q,R_0',U_0',D_0'$ of modulus coefficients, let $q$ be
the exponent of $Q$, $v_0$ that of the other three groups together,
and $P$ that of $U_0'(D_0')^2$. The sufficient weak tests are
\begin{equation}
 q\le\nu,\qquad P\le 2/7,\qquad
 \nu+v_0-P/2\le1/2,\qquad \nu+v_0+3P/2\le1.
\end{equation}
With fixed strict margins one has arbitrary logarithmic savings
in the progression discrepancy by the bilinear estimate in
Appendix A, including the extension to $\nu<1/2$ there.
Here and below the target $N$ is the residue in every progression.
In Dai and Li \cite[p.~46]{DL}, Proposition 7.1, the outer index is $d=1$ and
$a_1=N$ is permitted since $N L^{-B_I}\ll X\ll N$, as in Section~\ref{sec:uniform}.
The two splittings of the last three modulus factors use
the same convolution
\begin{equation}
     \lambda_R*(\lambda_U*\lambda_D)
        =(\lambda_R*\lambda_U)*\lambda_D ,
\end{equation}
where the subscripts refer to $R_0',U_0',D_0'$ respectively.
The remaining weight is independent of $Q$ and the two coefficient
matrices have rank at most one. Hence the extra size condition for
coefficients depending on $Q$ does not apply. The terminal polynomial
goes in $Q$. The other groups have primes above $Z$.
The fixed-rank boxes and dyadic subdivisions give the bounded
allocation counts required there.

In this application a discrepancy bound is $O_{A_0}(NL^{-A_0})$
for every fixed $A_0$ after summing against one full modulus
pattern, with the indicator difference in \eqref{hs:typeI}.
Use the original distinct positions for the sieve and for the
mean. In a bilinear discrepancy extend them to a full convolution.
As in Appendix A.3, the price of repeated outer primes is
$O((N+N^{.626})N^{-h+o(1)})$ at fixed lower exponent $h>0$.
Indeed sum $N/\ell+1+N/\varphi(\ell)$ over multiples of $p^2$
with $p\ge N^h$. The terminal primes are all below $N^h$.
For the Type I and Poisson estimates we can keep the original
squarefree moduli throughout.

Only $\nu\le H=1/2-x$ or $\nu\ge x$ will be needed. Put $x$ in
$R_0'$ or $Q$, respectively, and put $b$ in $D_0'$.
This gives nonnegative capacities
\begin{equation}
 A=\nu-q,\quad B=1/2-\nu-v_0+P/2,\quad C=1/8-P/2.
\end{equation}
The insertion proof of Appendix A.1 works without any condition
$x\le1/3$ once these capacities are nonnegative. Specifically at
$T=1/2+b$ use $Q,R_0'$ since $A+B=T-S\ge2u$ for the next size $u$
and already placed mass $S$. For the other option put $\delta=3z/8$.
While $C\ge0$ one has $A+B+C\ge2u+\delta$.
Use $Q,R_0',D_0'$ if the corresponding capacity reaches $u$, then
$U_0'$ if $B,C\ge u/2$. In the remaining cases use $D_0'$ if
$B<u/2$, and $U_0'$ if $C<u/2$. In both cases the new $B$ is
nonnegative, $C'>\delta-u/2\ge-\delta/3$, and $B'+4C'\ge0$
by $4\delta\ge3u/2$. Once $C'<0$ freeze it and use $Q,R_0'$ with
capacities $A',B'+4C'$ of sum at least $T-S'$. Here
$P\le1/4+2\delta/3\le2/7$. These arguments apply to all residual
positions passing the square tests, which follow from the cube
tests of the linear sieve.

Contract the modulus positions by $\kappa<1$ while keeping $\nu$
fixed. The slacks are at least $(1-\kappa)$ times
$\nu,2/7,1/2-\nu,1-\nu$, respectively. Endpoint errors $o(1)$
in $\nu$ are harmless. Fix $0<\eta<10^{-3}$, take
$c=.04$, $d_0=.001$, and choose the terminal support exponent
$\omega_0$ below $.0005$ and below
$(1-\kappa)\min(d_0,\eta)/8$. The short inputs below always have
$\nu\ge d_0-o(1)$, $\nu\le1/2-\eta+o(1)$ or lie even farther from
one half. In Section~\ref{sec:betterT3} use $d_*$ in place of
$d_0$ for these margins. Thus every modulus is at most $N^{.626}$ and the weak
moduli are below $N^{1/2-\epsilon}$ for some fixed $\epsilon>0$.
Choose the small loss parameters in Appendix A sufficiently
small relative to $(1-\kappa)\min(d_*,\eta)$, where $d_*=.00004$
will also be used in the three-variable estimate below.
The small-modulus large sieve from Appendix A applies on this
weak range with any single prime slot of a fixed positive exponent
bounded away from $1$.

\subsection{A Type I estimate}
\begin{lemma}\label{lem:typeI}
For squarefree $\ell\le N^{.626}$ coprime to $N$, squarefree $d\le
N^{.431}$, and separate coefficients $a_\ell,b_d\ll N^{o(1)}$, one has
for some absolute $\epsilon>0$
\begin{equation}\label{hs:typeI}
 \sum_{\ell,d} a_\ell b_d\sum_{d\mid t} w(t/N)
 \left(\mathbf1_{\ell\mid N-t}-\frac{\mathbf1_{(\ell,t)=1}}{\varphi(\ell)}\right)
      \ll_{A_*} N^{1-\epsilon+o(1)}.
\end{equation}
Here and below $w$ is zero outside the trim.
\end{lemma}
\begin{proof}
If $(\ell,d)>1$ both terms vanish. Otherwise replacing the coprime
mean by $N I_w/(\ell d)$ costs $O(\tau(\ell)/\varphi(\ell))$ per pair
by divisor inversion, hence $O(N^{.431+o(1)})$ in all.
Put $N-t=\ell k$. Poisson summation over $k\equiv N\overline{\ell}\pmod d$ (cf.\ \cite[proof of Lemma~4.9]{PM}),
with $w_0(u)=w(1-u)$, gives the same zero mode and nonzero terms
\begin{equation}
 \frac N{\ell d}\sum_{h\ne0}\widehat w_0(hN/(\ell d))e(hN\overline{\ell}/d),
 \qquad e(u)=\exp(2\pi i u).
\end{equation}
The coprime-mean replacement uses only the bounded variation of $w$.
For $w_0(u)=w(1-u)$, integration by parts gives
\begin{equation}
 |\widehat w_0(s)|\ll_{j,A_*} L^{B_Ij}(1+|s|)^{-j},\qquad
 \|\widehat w_0'\|_{L^1(\mathbb R)}\ll 1+L^{2B_I},
\end{equation}
the latter by twice integrating the transform of $u w_0(u)$ for
$|s|>1$. Thus the frequency truncation saves arbitrary powers
and partial summation costs at most fixed logarithmic factors.
On dyadic blocks $\ell\asymp R$, $d\asymp S$ truncate at
$0<|h|\le N^{.005}RS/N$ by rapid decay, with error $O_{A_*,A_0}(N^{-A_0})$ for
any fixed $A_0$ after taking enough derivatives. For fixed $h$ remove the factor $N/(RS)$.
Cauchy--Schwarz in $\ell$ removes $a_\ell$ and permits enlargement
to all integers in the dyadic interval before expanding the square.
Keep $(\ell,d)=1$ in the inner sum. Completion over this interval
bounds the square of the remaining sum by
\begin{equation}
 RN^{o(1)}\sum_{d,d'}\left(
 R\frac{(b,q)}q+\sqrt{q(b,q)}\right),
 \qquad
 d=gu,\ d'=gv,\ g=(d,d'),\ q=guv,\ b=hN(v-u).
\end{equation}
In fact the phase on $(\ell,q)=1$ is $e(b\overline{\ell}/q)$.
The zero Fourier mode is a Ramanujan sum divided by $q$ (see \cite[Example~4.7(1)]{PM}).
For the other modes the Weil bound for Kloosterman sums (see \cite{Weil}
for prime moduli and \cite[Corollary~11.12]{IK} for general moduli) gives
$\tau(q)\sqrt{q(b,q)}$ and the normalized geometric sums cost
$O(\log(2q))$. Partial summation inserts the two Fourier weights,
of variation at most a fixed power of $L$ after removing the prefactor.

The factors $g,u,v$ are pairwise coprime. Thus
$(b,q)\le g(|h|N,u)(|h|N,v)$ even on the diagonal.
For $M=|h|N$, $\sum_{j\asymp Y}(M,j)\ll Y\tau(M)$ by divisor
summation. Consequently
$\sum_{d,d'}(b,q)/q\ll S N^{o(1)}$ by summing $g$ and two reciprocal
sums, and $\sum_{d,d'}\sqrt{q(b,q)}\ll S^3N^{o(1)}$ by
$g\sqrt{uv}\le 2S$ and $\sum_g(S/g)^2\ll S^2$.
After summing frequencies the bound is
$N^{.005+o(1)}(R\sqrt S+\sqrt R\,S^{3/2})$,
with exponents at most $.8465$ and $.9645$, respectively.
The bound for the gcd sums is uniform in $N$ since
$\tau(|h|N)=N^{o(1)}$. This proves \eqref{hs:typeI}.
\end{proof}

\subsection{Two inputs with divisibility cutoffs}
Choose temporarily $l_0$ strictly between $l$ and $1/3$.
Use $\epsilon_N=B_I\log L/L$, so that $1-\epsilon_N\le v(t)<1$
on the trim. Define
\begin{equation}
 h(p)=\frac{2[v(p)-l_0]_+}{1-3l_0-\epsilon_N},\qquad
 R_c(t)=\mathbf1_{P^-(t)>N^c}.
\end{equation}
For large $N$ the denominator is positive. Consider
\begin{align}
 B_0(t)&=R_c(t)\sum_{d\mid t,\ d<N^x}\mu(d),\\
 J_0(t)&=R_c(t)\sum_{p\mid t,\ p\ {\rm prime}}
                h(p)\sum_{d\mid t/p,\ pd<N^x}\mu(d).
\end{align}
Both have the strong discrepancy estimate for every admissible
modulus pattern. To see this, group the outer divisor $a'=d$ or
$a'=pd$ first. Restrict it to squarefree $a'$ with
$P^-(a')>N^c$. Repeated primes in $pd$ or in $t$ are negligible,
since the number of integers with a square divisor of a prime
above $N^c$ is $O(N^{1-c})$ and all individual progression and
mean sums cost $N^{o(1)}$ by divisor bounds. The remaining expression
is a linear combination with bounded coefficients of
$\mathbf1_{a'\mid t}R_c(t/a')$, $a'<N^x$.

Expand the exclusion of $(Z,N^c]$ in $y=t/a'$ by decreasing primes,
stopping just after the extracted divisor first exceeds $N^{d_0}$.
With products $s$ of primes from that interval the two sums are
\begin{equation}
 \sum_{s\mid y,\ s\le N^{d_0}}\mu(s)\mathbf1_{P^-(y/s)>Z}
 +\sum_{\substack{s\mid y,\ s>N^{d_0}\\s/P^-(s)\le N^{d_0}}}
          \mu(s)\mathbf1_{P^-(y/s)\ge P^-(s)}.
\end{equation}
In the stopped sum $d_0<v(s)\le d_0+c<H$.
Use $s$ alone as the short input. The ordering condition separates
into prime intervals of ratio $1+L^{-B}$ with arbitrary fixed large
$B$ as in Appendix A.3. Indeed integers having two prime factors
above $Z$ within this ratio number
$O(N(L^{1-B}+1/Z))$ by summing reciprocal products.
Cauchy--Schwarz with ordinary divisor moments \cite[Lemma~1.3]{PM} absorbs the resulting
error. The short character estimate follows by fixing every prime
of $s$ except the largest, applying Siegel--Walfisz \cite[p.~2]{Vau} at the endpoints
of its permitted interval and summing the remaining divisors with
logarithmic losses. This includes the single-prime case and the
condition $s/P^-(s)\le N^{d_0}$.
In the first sum expand the exclusion up to $Z$ by M\"obius inversion.
Divisors above $N^{1/\log L}$ have negligible reciprocal mass to
arbitrary logarithmic order by Rankin's bound (cf.\ \cite[Section~4.3]{L}) with $1/\log Z$,
as in Appendix A.3. The completed multiplier is squarefree
by the disjoint prime ranges, and its exponent is at most
$x+d_0+1/\log L<.431$ for large $N$.
Its grouped coefficient is divisor bounded. Thus \eqref{hs:typeI}
applies. This is the step which removes $T\le1-x$.

\subsection{Removing the centrally factorizable inputs}
Call $t$ central if it has a divisor $d$ with
$d\ge N^x$ and $t/d\ge N^x$. Let $B,J$ equal $B_0,J_0$ off
the central set and vanish on that set. Their strong discrepancy
estimates hold after an error near one half, handled as follows.

On the central set expand each squarefree rough $t$ into its
individual prime slots. Their number is bounded by $1/c$.
Each coefficient above becomes a finite sum of bounded products
of prime weights and tests on subset products against $N^x$.
Use a central subset and its complement as the two inputs, choosing
the first pair with a side of exponent at most $1/2-\eta$ whenever
one exists, in a fixed order on labeled positions.
One may label all prime permutations and divide by the factorial,
so no ordering inequalities are needed. For each fixed $\eta>0$
we have $v(t)>1-2\eta$ on the trim for sufficiently large $N$.
Thus a side of exponent at most $1/2-\eta$ is uniquely the shorter
side of that pair, and we use it as the short input.
The separation can be made literal by placing each prime in an
interval of ratio $1+L^{-B}$ first. In the discrepancy estimates only, omit boxes crossing a wall
at $N^x$ or $N^{1/2-\eta}$ for any involved subset product.
The associated integers have a divisor in a relative
$O_c(L^{-B})$ neighborhood of that wall, hence number
$O_c(N(L^{-B}+N^{-x}+N^{-1/2+\eta}))$.
For clarity, the absolute discrepancy from a set of $V$ exceptional
inputs on the trim is bounded up to a constant by
\begin{equation}
 \sum_{t\ {\rm exceptional}}\tau(t)^{O(1)}
    \left(\tau(N-t)^{O(1)}+L^{O(1)}\right)
 \ll\sqrt{NV}\,L^{O(1)}
\end{equation}
by Cauchy--Schwarz and fixed divisor moments. This uses the actual
congruence $\ell\mid N-t$ and the reciprocal totient sum for the
mean. Taking $B$ large enough absorbs the loss. The tests and choice
of product now depend only on the box. On all processed boxes the
short exponent is between $x-o(1)$ and $1/2-\eta+o(1)$.
Fixing all but one prime and applying Siegel--Walfisz, with partial
summation for $h(p)$, verifies the short character hypothesis.
The complementary coefficient is divisor bounded. Repetitions
can be dropped as before. The smooth trim separates by Mellin
inversion. After restricting both inputs to dyadic intervals, the
absolute estimate for truncating this integral extends to
$t\ll N$, with $|N-t|$ in the divisor bound. At $t=N$
use the direct bound $N^{.626+o(1)}$ for the sum of absolute
weights. Twists up to a fixed power of $L$ suffice, and their
variation costs only powers of $L$. All such losses can be
absorbed at fixed $c$.

Define $B_\eta,J_\eta$ by subtracting from $B_0,J_0$
the central coefficients only where at least one of the two central
factors has exponent at most $1/2-\eta$. The preceding argument gives
the strong estimates for $B_\eta,J_\eta$. On the rest of the central
set both factors of an available central pair lie within $2\eta$ of
one half. Thus, up to an error $E$ bounded by a fixed multiple of the
indicator of a square of a prime above $N^c$ dividing $t$, one has
\begin{equation}
 |B_\eta-B|,\ |J_\eta-J|\le G+E,\qquad
 G(t)=C_x\sum_{uv=t}R_c(u)R_c(v)W_\eta(u).
\end{equation}
Here $C_x$ is large enough at fixed $l_0$, and $0\le W_\eta\le1$
is smooth, equal to one on $[N^{1/2-2\eta},N^{1/2+2\eta}]$ and
supported between half and twice those endpoints respectively,
with $(u\,d/du)^j W_\eta(u)\ll_j1$ for every fixed $j$. By Lemma~\ref{lem:roughmass}
the weighted mass is $O_{A_*,x,l_0}((\eta+L^{-1})I_w N/L)$.
For its discrepancy apply the same stopped expansion to
the first factor, then to the second on the completed terms of the
first. Stopped terms use the same short input. For two completed
variables the two-dimensional Poisson and Weil estimate of
Appendix A.3 costs $N^{o(1)}\sqrt\ell$ per modulus and fixed
multiplier, of total exponent at most
$2d_0+3(.626)/2+o(1)<1$. Thus $G$ has strong discrepancy as well.

\subsection{Exact values away from the central set}
Consider a squarefree rough $t$ outside that set. For each subset of
its primes the logarithmic size is either $<x$ or $>v(t)-x$.
If a prime $r$ of $t$ has $v(r)\le v(t)-2x$, toggling it in a
subset preserves which of these two alternatives holds. The two
M\"obius signs cancel. Hence $B(t)=0$. The same involution gives
$J(t)=0$ since every distinguished $p$ with $h(p)>0$ has
$v(p)>l_0>1-2x$ and so differs from $r$.

Otherwise every prime has exponent $>v(t)-2x$.
There are at most six prime factors for sufficiently large $N$,
since $7(1-2x)>1$. At even rank complement pairs have the same
sign and precisely one member of each pair has sum below $x$.
Thus $B(t)$ is half the sum of all signs, hence zero.
At rank one $B(t)=1$. At rank three a singleton above $v(t)-x$
would leave two primes of total below $x$. In that case all subsets excluding
this singleton have size $<x$, and $B(t)=0$. In the other case
$B(t)=1-3=-2$.
At rank five every pair has size $<x$, since otherwise the
complementary triple would have total $<x$ but each of the
three primes has exponent $>v(t)-2x$ and $3(1-2x)>x$.
Thus $B(t)=1-5+10=6$.

Consequently on the trim, outside repeated factors,
\begin{equation}
 B=\mathbf1_{\mathbb P}-C_3+C_5,\qquad
 C_3=2\mathbf1_{T_3},\quad C_5=6\mathbf1_{T_5},
\end{equation}
where $T_3$ denotes products of three distinct primes with each
size below $x$, and $T_5$ products of five distinct primes with
every pair sum below $x$. Each of these two conditions implies
noncentrality and forces each prime to exceed $N^{v(t)-2x}$
by taking complements of two singletons or two pairs.
These are rough inputs. For their weak discrepancy use a single
prime and the short-modulus estimate above, separating pair
boundaries as in the central-set argument.

If $h(p)>0$, $v(p)<x$ and no toggling occurs then every other prime $r$ has
$v(p)+v(r)>l_0+v(t)-2x>x$ for large $N$ since $l_0>3x-1$.
Thus the inner sum in $J_0$ for a contributing $p$ is exactly one.
Moreover $pr$ must have size above $v(t)-x$, so
\begin{equation}
 v(r)>1-x-v(p)-\epsilon_N.
\end{equation}
In particular on squarefree inputs $J\ge0$, and $J\ge C_3$ since on $T_3$
all three primes are below $N^x$ and the sum of the three weights
is at least $2(v(t)-3l_0)/(1-3l_0-\epsilon_N)\ge2$.
Here a slot with zero weight contributes zero to the sum.
This argument uses the cutoff $pd<N^x$ before any stopped expansion.
There is no need to treat an intermediate prime $d$ with
$v(p)+v(d)<x$ by itself. All further divisor choices up to the cutoff
occur in the same truncated M\"obius sum.

\subsection{Mass estimates}
Use units $I_wN/L$ for input masses, and write $b_3,b_5,g'$ for
the respective masses of $C_3,C_5,J$. We may ignore errors tending
to zero as $N\to\infty$ at fixed parameters.
By Lemma~\ref{lem:slot}, for any fixed number of indexed prime
slots with sizes bounded away from zero the limiting mass is the
simplex integral with density $1/\prod_i u_i$. This holds uniformly
in $I$, including for the bounded weights depending on $\epsilon_N$
here, by their uniform convergence away from the proper walls.
Thus $b_3$ is bounded by $2/3!$
times the integral of
$1/(u_1u_2u_3)$ on $\sum u_i=1$, $u_i\le x$ in two free
coordinates. To see $b_3\le B_3$, note that the area is $\Delta^2/2$, the product $V=u_1u_2u_3$ lies between
$x^2(1-2x)$ and $1/27$, and its mean is
$1/27-\Delta^2/36-\Delta^3/135$ by integrating over
$u_i=x-\Delta t_i$, $\sum t_i=1$. Apply
$1/V\le27+(1-27V)/(x^2(1-2x))$.

For $x<.4$ the two largest prime sizes sum to at least
$2v(t)/5>x$ for large $N$, so $T_5$ is empty. At $x=.4$
the situation on the trim requires a separate bound. Complementing
two pairs shows that each prime size exceeds $.2-\epsilon_N$.
Pairing any prime with another then bounds its size by
$.2+\epsilon_N$. At $x=.4$ every prime belongs to
$[N^{.2}L^{-B_I},N^{.2}L^{B_I}]$, whose reciprocal prime sum
is $O_{B_I}(\log L/L)$ by partial summation. For each product
$d$ of the first four, $N/d\ge N^{.2}L^{-4B_I}$, and the last
prime belongs to an interval of length $|I|N/d$. Its count is
$\ll_{A_*} |I|N/(dL)$ by the same prime estimate. The total is
$O_{A_*,B_I}(|I|N(\log L)^4/L^5)=o(I_w H_N)$ even with the bounded
exact mark count and roughness indicator. We discard this term
before sieve substitution.
For $x>.4$ write $u_i=1-2x+(10x-4)t_i$ so that $t_i\ge0$,
$\sum t_i=1$. The two largest $t_i$ have sum at most $1/2$.
On the chamber $t_1\le\cdots\le t_5$ use spacings
$b_i'=(6-i)(t_i-t_{i-1})$, $t_0=0$. Their sum is one, and
the restriction becomes
\begin{equation}
 b_2'+(8/3)b_3'+6b_4'+6b_5'\le 1 .
\end{equation}
This linear change has constant Jacobian, so exactly $1/96$ of
the simplex volume remains after imposing the restriction, also
after summing permutations. The density is bounded above by
$(1-2x)^{-5}$. Multiplying the resulting volume by $6/5!$ gives
$b_5\le B_5$.

For $J$ keep the necessary roughness on $t/p$ just proved.
Use fixed small intervals for $v(p)$ with the roughness cutoff
lowered to the value at the right endpoint minus an arbitrarily
small fixed number. After the large-$N$ limit shrink the intervals
and that loss, then take $l_0\downarrow l$. The usual
complete-product mass calculation gives
\begin{equation}\label{hs:g}
 \limsup_{l_0\downarrow l}\limsup_{N\to\infty}\sup_{I\in\mathscrI_N}g'
 \le \int_l^x \frac{2(v-l)}{1-3l}\,
 \frac{\omega((1-v)/(1-x-v))}{v(1-x-v)}\,dv
 \le g ,
\end{equation}
where $\omega$ denotes Buchstab's function \cite[p.~1245, (7)]{Buch}. Indeed
$(1-v)/(1-x-v)\ge2$ since $v\ge l\ge1-2x$.
The bound $\omega\le71/125$ on this range follows as in
Appendix B from the tangent to $\log$ at $125/71$
and the delay equation. The function $1/(v(1-x-v))$ is convex,
and the mean of $v$ under $(v-l)\,dv$ is $(l+2x)/3$.
Its endpoint chord proves the stated bound.
For $x\le.4$ the argument of $\omega$ is at most three,
so the integral instead has density
$(1+\log(x/(1-x-v)))/(v(1-v))$ times $2(v-l)/(1-3l)$,
giving the two-chord option above. In detail, use
\begin{equation}\label{eq:chords}
 g_{\rm two}=\frac{(x-l)^2}{12(1-3l)}
       \left(Q_x(l)+6Q_x((l+x)/2)+5Q_x(x)\right).
\end{equation}
For $x\le.4$ put $z=1-x-v$, $r=(x-z)/(x+z)$ and
$Q_x(v)=(1+2r+2r^3/(3(1-r^2)))/(v(1-v))$.
This raises the endpoints of each chord by the positive logarithm
series. Convexity of the exact density follows on writing
$A=1+\log(x/z)$ and using
$v^3(A/v)''=(v/z-1)^2+1+2\log(x/z)$ and convexity of $A/(1-v)$.
For $x>.4$ use $Q_x(v)=71/(125v(1-x-v))$ instead.
In both cases the three weights are the integrals of the two linear
interpolants against $2s\,ds$ on the unit interval with knot $1/2$.
We use \eqref{eq:chords} throughout. We require $B_3<1$,
but $g_{\rm two}$ can exceed one since it multiplies a nonnegative
gap.

\begin{proof}[Proof of Proposition~\ref{prop:large}]
Increase the constant in $E$ to absorb every repeated-factor
error above. Take
\begin{equation}
 A=B_\eta+J_\eta+2G+2E,\qquad J_+=J_\eta+G+E.
\end{equation}
On squarefree inputs $B+J\ge0$ by $J\ge C_3$ and the identity
for $B$. Hence $A,J_+\ge0$ there by the central error bounds.
Choosing $E$ sufficiently large gives the same conclusion on
the remaining inputs, since the number of rough prime slots is
bounded. The identity
\begin{equation}
    A+C_3-C_5-J_+=B_\eta+C_3-C_5+G+E
\end{equation}
shows, increasing the constant of $E$ if necessary, that on the trim
\begin{equation}
 \mathbf1_{\mathbb P}\le A+C_3-C_5-J_+
                \le \mathbf1_{\mathbb P}+2G+2E .
\end{equation}
The masses of $A,J_+$ are $1-b_3+b_5+g'$ and $g'$, respectively, up to
$O_{x,l_0,A_*}(\eta)+o(1)$. All components have the needed
discrepancies. Primes in the moduli that divide $N$ are omitted
as in Appendix A. Removing coprimality in the mean costs a power saving
because all non-error inputs are rough to exponent $c$.
Indeed each common prime $p>N^c$ divides only moduli of total
reciprocal totient weight $\ll L^{O(1)}/p$, and a fixed $t$
has at most $1/c$ such primes. For $E$ the direct absolute
divisor bound is $O(N^{1-c+o(1)})$ on the trim.

Multiply first by the nonnegative prescribed mark count and the
exact residual roughness indicator. For an upper bound apply the
strong upper sieve to $A$, the weak upper sieve to $C_3$, the weak
lower sieve to $C_5$ and the strong lower sieve to $J_+$.
For a lower bound reverse these choices and charge $2G+2E$ by
the strong upper bound and the absolute error estimate.
For either lower polynomial use zero when its residual is at
most $2a$, including any nonpositive residual. When $x\le.4$
omit the separate $C_5$ comparison as justified above.
In particular $m\ge1/2$ never calls for a weak upper sieve.

Consequently the upper cost, after dropping the favorable weak
lower term on $C_5$, is
\begin{equation}
 U_1+b_3(U_0-U_1)+g'(U_1-L_1)+b_5 U_1,
\end{equation}
and the lower estimate is
\begin{equation}
 L_1-b_3(L_1-L_0)-g'(U_1-L_1)-b_5(U_0-L_1).
\end{equation}
Omit the $b_5$ terms for $x\le.4$.
These formulas use $U_0\ge U_1\ge L_1\ge L_0$ when all are
defined. This follows from $F\ge1\ge f$ and monotonicity of the
linear sieve functions (see \cite[pp.~308--309]{Iw} for their definition). Thus the upper cost increases and the lower
bound decreases when $b_3,b_5,g'$ are replaced by upper bounds.
The contraction gives the same factor $1/\kappa$ as in Appendix A.
At fixed $l_0,\eta,\kappa$ take the large-$N$ limit and the
residual mesh and terminal limits of Appendix A.4 first.
Then send $\eta$ to zero, $l_0$ down to $l$ and $\kappa$ to one.
This proves \eqref{hs:upper} and \eqref{hs:lower}.
\end{proof}

\section{Assignments of the remaining primes}\label{sec:continuation}
\subsection{Additional continuation intervals}
Use the notation of Appendices A.1 and A.5. Thus $s$ is the mass of all prescribed marks and $q$ the mass in $Q$.
Take $T=5/8-\delta>s$, $0\le\delta\le3/56$.
For an assignment of the marks let
\begin{equation}
  C=1/8-P/2,\qquad w=q+T-s,\qquad
  A=\nu-q,\qquad B=w+\delta-C-\nu.
\end{equation}
Thus $A+B+C=5/8-s$ and the four length tests are exactly
$P\le2/7$ and $A,B,B+4C\ge0$. Here $w$ denotes an exponent.
Require $P\le2/7$. Let $z$ bound the sizes in the continuation,
taken in nonincreasing order. Each next position $r$ satisfies
$S+2r\le T$ with $S$ the mass placed so far.
One may use $z=\min(a',(T-s)/2)$ by the square tests. If only
an upper residual polynomial occurs, one may instead take
$z=\min(a',(T-s)/3)$ by its first cube test.
All tests are before contraction. Retain the interval
$[q,w+\delta-\max(C,-3C)]$ if $-\delta/3\le C\le\delta$.
This is exactly the frozen continuation already available in
Appendix A.5.

Suppose $C>\delta$. Put $U=w+\delta-C$.
The union of the following nonempty intervals supports $T$.
\begin{equation}
 [q,\min(U,q+\delta)],\qquad
 [\max(q,w-C-\delta/3),U],\qquad
 [\max(q,w-2(C+\delta/3)),w-2(C-\delta)] .
\end{equation}
For the first, the initial capacities $A,B,C$ are nonnegative
and $A\le\delta$. Ignore $A$ and place every further position
in $R_0$ or $D_0$. Before placing $r$ one has
$B+C=T-S+\delta-A\ge2r$. Hence either $B$ or $C$ accepts $r$,
and both stay nonnegative.

For the other two intervals take $j=2,1$, respectively.
Write $A=\nu-q$, $X=T-s-A$. By the endpoints,
$A,X\ge0$ and $C-jX/2\in[-\delta/3,\delta]$.
Place each further position in $Q$ if it fits there, and
otherwise give it digit $j$. The total mass $x'$ of positions
outside $Q$ is at most $X$. Indeed, just before putting $r$ outside
$Q$ the remaining capacity there is less than $r$. The square
test gives $y+x'+2r\le T-s$, where $y$ is the additional mass
in $Q$ and $x'$ the additional mass outside $Q$. Since $y>A-r$,
we have $x'+r<X$. Thus at each stage $C'=C-jx'/2\ge-\delta/3$
and
\begin{equation}
 B'=X+\delta-C-(1-j/2)x'
    \ge \delta-(C-jX/2)\ge0 .
\end{equation}
Moreover $B'+4C'$ is smallest at $x'=X$, where it is
$\delta+3(C-jX/2)\ge0$. The digit bound follows from
$1/4+2\delta/3\le2/7$.

\subsection{A criterion in terms of \texorpdfstring{$C$}{C}}
When $C>\delta$, the whole interval $[q,U]$ supports $T$
if there is no integer $j\ge0$ such that
\begin{equation}
 (1+4j/3)\delta<C<(j+1)z/2-\delta/3 .
\end{equation}
To prove this maintain the same condition at the current $C,z$,
decreasing $z$ to the most recently placed size. Freeze when
$-\delta/3\le C\le\delta$. Otherwise use $Q$ if possible.
If not, one has $B+C>r+\delta$. When $C\ge r$, put $r$ in
$D_0$. The new $C-r$ passes the condition with $z'=r$.
Indeed a failure at $j$ would imply $r>8\delta/3$ by comparing
the two strict bounds. Adding $r$ would then give
\begin{equation}
 (1+4(j+2)/3)\delta<C<(j+3)r/2-\delta/3
                         \le (j+3)z/2-\delta/3,
\end{equation}
a failure at $j+2$ before placement.

If $C<r$, the test at $j=0$ gives $C\ge r/2-\delta/3$. Use
digit $1$ when $C\le r/2+\delta$. Otherwise $C\ge r-\delta/3$.
Indeed this follows from $C>r/2+\delta$ when $r\le8\delta/3$,
and from the test at $j=1$ when $r>8\delta/3$, since then
$C>7\delta/3$. Use digit $2$ in this second case. In either case
$C'=C-ir/2\in[-\delta/3,\delta]$. The updated capacities
satisfy $B'+C'>\delta$, whence $B'\ge0$ and
$B'+4C'>\delta+3C'\ge0$. Freezing now uses only $Q,R_0$.
For $C'\ge0$ their total capacity is $5/8-S-C'$, and for
$C'<0$ the effective capacity is $5/8-S+3C'$. Each is at
least $T-S$ after placement of mass $S$.

\subsection{Checking coverage}
For low marks the union may either contain $[0,1/3]$ or contain
$[0,1/8]\cup[1/3,1/2]$. In the second case if no individual
input factor has size $>2/3$, there is a subset with mass
in $[1/3,2/3]$. Take one such factor if present. Otherwise all
sizes are $<1/3$ and the first partial sum at least $1/3$ suffices.
Use the subset or its complement of size at most $1/2$.
The near-half products have already been removed as in Appendix A.2. A single factor above $2/3$ allows completion
as in Appendix A.3. The small interval covers the stopped
divisors as before.
For a large mark $x>1/3$ require coverage of $[0,1/2-x]$
and $[x,1/2]$ and retain the exceptional input treatment.
The upper-only choice of $z$ must not be used for a strong
comparison requiring both upper and lower auxiliary polynomials.
Nothing in these continuations changes the contraction margins.

\section{A higher level for the three-prime correction}
\label{sec:betterT3}
\begin{proposition}\label{prop:three}
Suppose there is one marked prime, with $1/3<x\le .3999$.
Keep the strong total level $T$ of Proposition~\ref{prop:large} and let
\begin{equation}\label{eq:theta}
 1/2\le\theta_3\le\min(.530,T),\qquad R_3=\theta_3-x.
\end{equation}
In \eqref{hs:upper} one may replace $B_3(U_0-U_1)$ by $B_3(U_3-U_1)$,
where $U_3$ is the upper coefficient at $R_3$. Here $B_5=0$.
\end{proposition}

The improvement concerns the positive input $C_3$ in the upper estimate.
We start with a bilinear estimate for the complete sums that arise
after Poisson summation.

The bound in \cite[Theorem~1.1]{WIII} depends on the size of the
frequency set. For modified coefficients, the example in
\cite[Section~13.1]{WIV} shows that norm and support bounds alone
do not force cancellation in a dense band. The three-prime sum here
leads to the twisted correlation~(4.3).

\subsection{The correlation estimate}
Write $e_q(z)=\exp(2\pi i z/q)$. For an odd prime $p$ and
$a\in\mathbb F_p^\times$ set
\begin{equation}
 K_p(a)=p^{-1}\sum_{u,v\in\mathbb F_p^\times}
                  e_p(u+v+a/(uv)).
\end{equation}
We use Remark~6.10 and Proposition~6.11 of Polymath
\cite[pp.~2150--2151, (6-12)]{PM}.
They give $|K_p(a)|\le3$ and, for units $a,b$ and any $h$,
\begin{equation}
 \left|\sum_{u\bmod p}^{*}
 K_p(au)\overline{K_p(bu)}e_p(hu)\right|
      \ll p^{1/2}(p,a-b,h)^{1/2}.
\end{equation}
Indeed take $m=3$ in (6-12) and change variables to $y=au$.
The second multiplier is $b/a$ and the additive frequency is
$h/a$. Only $a=b$, $h=0$ in $\mathbb F_p$ requires the trivial
bound $9(p-1)$.
The twist in (4.3) is essential. To distinguish the two extensions
at zero, let $\widetilde K_p$ denote the defining double sum with
its factor $1/p$ also at zero, so that $\widetilde K_p(0)=1/p$.
For $k\ne0$, summation over $u$ forces the two internal variables
to have product $-a/k$, giving
\begin{equation*}\tag{4.3a}
 \sum_{u\bmod p}\widetilde K_p(au)e_p(ku)
 =\sum_{v\in\mathbb F_p^\times}e_p\bigl(v-a/(kv)\bigr).
\end{equation*}
Extending by zero instead subtracts $1/p$ from the right side.
The proof uses (4.3) on units directly.

For odd squarefree $Q$ put $K_Q(u)=\prod_{p\mid Q} K_p(c_p u)$ on
units, extending by zero elsewhere. The $c_p$ are any fixed local
units. By the Chinese remainder theorem the corresponding complete
correlation for unit multipliers $a,b$ is bounded by
$Q^{1/2+o(1)}(Q,a-b,h)^{1/2}$. The additive frequency changes
only by a local unit and the factor $O(1)^{\omega(Q)}$ is harmless.
For $Q=1$ take $K_Q=1$.

\begin{lemma}\label{lem:bilkl}
Suppose $M,V\ge1$ and $M,V,Q\le N^{O(1)}$.
For coefficients bounded by $N^{o(1)}$ we obtain
\begin{equation}\label{hs:bilkl}
 \left|\sum_{1\le m\le M,\ 1\le n\le V}
        \alpha_m\beta_n K_Q(mn)\right|
 \le N^{o(1)}
 \left(M\sqrt V+\sqrt M\,VQ^{1/4}+MVQ^{-1/4}\right).
\end{equation}
\end{lemma}
\begin{proof}
Use Cauchy--Schwarz in $m$ and extend the second moment to all
integers with a fixed nonnegative smooth majorant of $[0,1]$
at scale $M$. The $n$ variables may be restricted to units.
Opening the square and applying Poisson summation in $m$, the
second moment before the exterior Cauchy factor is at most
\begin{equation}
 N^{o(1)}\frac M{\sqrt Q}
   \sum_{d\mid Q}\sqrt d\, V(1+V/d)(1+Q/(Md)).
\end{equation}
Indeed majorize $(Q,n_1-n_2,h)^{1/2}$ by the sum of $\sqrt d$
over common divisors. There are at most $V(1+V/d)$ pairs with
$d\mid n_1-n_2$, including the diagonal. The Fourier weights on
multiples of $d$ sum absolutely to $O(1+Q/(Md))$, including
frequency zero. Using $1\le d\le Q$ the four terms are bounded by
\begin{equation}
 N^{o(1)}\left(MV+MV^2/\sqrt Q+V\sqrt Q+V^2\sqrt Q\right).
\end{equation}
The last absorbs the third since $V\ge1$. Multiplying by the
exterior Cauchy factor $MN^{o(1)}$ and taking square roots
proves \eqref{hs:bilkl}.
\end{proof}
In particular, arbitrary coefficients
on a product of two frequency variables are allowed after grouping
a separated weight by the product.

\subsection{Three smooth variables}
\begin{lemma}\label{lem:smooth}
Suppose $q\le N^{.530}$ is odd and squarefree, $(a,q)=1$.
Let $X=X_1X_2X_3\ge N^{.9997}$, $1\le X_i\le N^{.4001}$.
For smooth functions $W_i$ supported on $[1/2,2]$ with each fixed
derivative bounded by a power of $L$, one has for a fixed $\sigma>0$
\begin{equation}\label{hs:three}
 \sum_{n_1,n_2,n_3}\prod_i W_i(n_i/X_i)
 \left(\mathbf1_{n_1n_2n_3\equiv a\bmod q}-
       \frac{\mathbf1_{(n_1n_2n_3,q)=1}}{\varphi(q)}\right)
   \ll \frac Xq N^{-\sigma}.
\end{equation}
The same power bound holds with a smooth factor of fixed compact
support in $n_1n_2n_3/X$ away from zero, with the same derivative bounds.
\end{lemma}
\begin{proof}
Mellin inversion
introduces twists of the individual ratios to a purely imaginary
power $i\tau$, whose derivatives up to any fixed order cost a
fixed power of $1+|\tau|$. The proof below needs only finitely
many derivatives. On a product dyad with multiplier $b'$,
put $\lambda=b'X/N$ and insert
$\Psi(y)=\chi(y)w(\lambda y)$, where $\chi$ is smooth and compactly
supported in $(0,\infty)$, equal to one on $[1/8,8]$.
Then $\lambda\ll1$ wherever the dyad contributes.
For $\widetilde\Psi(\tau)=\int_0^\infty\Psi(y)y^{-i\tau}\,dy/y$,
integration by parts in $\log y$ gives
\begin{equation}
 \int_{\mathbb R}|\widetilde\Psi(\tau)|(1+|\tau|)^j\,d\tau
 \ll_{j,B_I} L^{B_I(j+2)}
\end{equation}
for every fixed nonnegative integer $j$, with no restriction
that $\lambda$ be bounded away from zero. This absorbs the finite
derivative costs of the individual Mellin twists in Poisson
summation.

Apply Poisson summation in the three variables. Its prefactor is
$X/q^3$. Denote the complete progression transform by $S(\mathbf h)$
and that of the subtracted mean by $S_0(\mathbf h)$.
If any $h_i=0$ the two transforms coincide. With the other two
residues fixed there is exactly one admissible value for the
missing residue if both are units and none otherwise. This is
also the sum of the mean over the missing residue.
For the other terms take $H_i=N^{.00001}q/X_i$, truncating at
$1\le |h_i|\le H_i$ with arbitrary power saving by rapid decay.
If any $H_i<1$ this leaves nothing. Write
\begin{equation}
 d_i=(h_i,q),\qquad D=d_1d_2d_3,\qquad
 s=[d_1,d_2,d_3],\qquad Q=q/s .
\end{equation}
There are $N^{o(1)}$ choices of $(d_1,d_2,d_3)$.
A choice with any $d_i>H_i$ is empty.
The mean transform is $\prod_i c_q(h_i)/\varphi(q)$ in terms of
Ramanujan sums \cite[(4-6)]{PM}, so $|S_0|/q\le N^{o(1)}D/q^2$.

For the progression transform, at $p\mid q$ let $j$ be the
number of frequencies divisible by $p$. If $j=0$, change variables
by multiplying each local residue by its frequency and the CRT
unit $\overline{q/p}\bmod p$. The local sum divided by $p$
becomes $K_p(a\overline{q/p}^{\,3}h_1h_2h_3)$.
If $j\ge1$, summing the residue at a zero frequency first gives
the local sum $(-1)^{3-j}(p-1)^{j-1}$. After division by $p$ its
absolute value is at most $p^{j-2}$. Hence $S/q$ at fixed
$(d_i)$ equals a constant of absolute value at most $D/s^2$
times $K_Q(u_1u_2u_3)$, where $h_i=d_i u_i$.
Signs of the frequencies and the factors $d_i$ at primes of $Q$
are absorbed into the units $c_p$. The conditions $(u_i,q/d_i)=1$
are separate restrictions on the three summation variables.

Relabel so $H_1\ge H_2\ge H_3$. Use \eqref{hs:bilkl} with
$M=H_1H_2/(d_1d_2)$, $V=H_3/d_3$, grouping $|u_1u_2|$ by its
product, separately for each sign pattern. The Fourier weights
are $L^{O(1)}$ and the grouped coefficient
costs at most a divisor factor. After multiplication by $D/s^2$
the three terms are bounded, respectively, by
\begin{equation}
 N^{o(1)}\left(H_1H_2\sqrt{H_3}
       +\sqrt{H_1H_2}\,H_3 q^{1/4}
       +H_1H_2H_3q^{-1/4}\right).
\end{equation}
Indeed the extra factors are $\sqrt{d_3}/s^2$,
$\sqrt{d_1d_2}/s^{9/4}$ and $s^{-7/4}$, all at most one.
The mean contributes at most $N^{o(1)}H_1H_2H_3/q^2$ and is
absorbed. Put $H_*=H_1H_2H_3=N^{.00003}q^3/X$.
Divide the displayed bounds by $q$ to account for the desired
$X/q$ scale. The first is at most
$N^{.000025}q^{3/2}N^{.4001/2}/X$.
The second is bounded by $H_*^{2/3}q^{-3/4}$ since
$H_3\le H_*^{1/3}$, the third by $H_*q^{-5/4}$.
All save fixed powers, since
\begin{equation}
\begin{gathered}
 .000025+1.5(.530)+.4001/2=.995075<.9997,\\
 .00002+1.25(.530)<2(.9997)/3,\qquad
 .00003+1.75(.530)<.9997 .
\end{gathered}
\end{equation}
The smallest exponent saving before $N^{o(1)}$ losses exceeds
$.0039$. Thus \eqref{hs:three} holds, for instance with
$\sigma=.003$, uniformly in reduced $a$ and including nonunit
frequencies. No distribution assertion for arbitrary boxes is
inferred from an estimate for the unsplit divisor function.
\end{proof}

\subsection{Three rough blocks}
Put $d_*=.00004$, $c=.04$ and choose $\omega_0$ as in the
large-mark argument with the additional restriction
$\omega_0<(1-\kappa)\min(d_*,\eta)/8$.
For $1/3<x\le .3999$ consider the product weight
\begin{equation}\label{hs:roughthree}
 F_x(t)=\frac13\sum_{b_1b_2b_3=t}
              \prod_{i=1}^3\mathbf1_{1<b_i<N^x}R_c(b_i).
\end{equation}
For the moduli of the residual
sieve at total level $\theta_3$, this weight has arbitrary
logarithmic savings in the discrepancy. In fact these moduli
are at most $N^{\kappa\theta_3+\omega_0}\le N^{.530}$.
For direct use of \eqref{hs:three} keep the original squarefree
moduli, coprime to $N$ and hence odd. For the bilinear estimates
extend to the full convolution in discrepancy only, with the
repeated-prime error bounded in Section~\ref{sec:highswitch}. The terminal primes below $N^h$ are
disjoint from the outer positions, which use distinct primes. Their
residual positions fit the original assignments at level $T$ since
the square tests after the prescribed marks at the smaller level
imply the corresponding tests at $T$.

On the trim each block has exponent at least $1-2x-o(1)$.
Smooth the size boundaries over relative width $L^{-B}$ and take
smooth dyadic partitions. As in the large-mark argument, a boundary
of fixed positive exponent $v$ costs at most
$O(N(L^{-B}+N^{-v}))$ affected integers, giving arbitrary
logarithmic savings by divisor moments for large $B$.
Apply the stopped expansion of the large-mark argument with
threshold $N^{d_*}$ successively to the three factors, expanding
the next only when the earlier ones use the completed part.
A stopped divisor $s$ qualifies as the short input since
\begin{equation}
                d_*<v(s)\le c+d_*<1/2-x.
\end{equation}
The other factors, including earlier extracted divisors, enter the
divisor-bounded complementary coefficient. Separate the ordering
of least prime factors as in the preceding proof. The same
Siegel--Walfisz argument applies, since the new short coefficient
only uses $s$ and the ordering cutoff. Mellin separation of
the smooth dyadic weights permits all the fixed logarithmic losses.

In the remaining terms all three divisors are at most $N^{d_*}$.
Expand the three residual exclusions up to $Z$ by M\"obius
inversion as before, retaining divisors through $N^{1/\log L}$.
The discarded terms have arbitrary logarithmic savings by
the same Rankin and divisor-moment estimates, applied in each
of the three positions. Fix the three resulting multipliers
$b_i'$ and put $b'=b_1'b_2'b_3'$. They satisfy
\begin{equation}
             b'\le N^{3d_*+3/\log L}.
\end{equation}
The free smooth lengths satisfy $X_i\le N^{.4001}$, and
$X=X_1X_2X_3$ satisfies
\begin{equation}
       N L^{-B_I}/b'\ll X\ll N/b',\qquad X\ge N^{.9997},
\end{equation}
for large enough $N$, since $3d_*=.00012$ and $3/\log L=o(1)$.
A multiplier sharing a prime with the modulus $q$
gives zero in both terms. Otherwise use \eqref{hs:three} with
$a=N\overline{b'}\bmod q$, including the smooth trim by Mellin
separation. Summing $X/q\ll N/(b'q)$ with the divisor weights
on the multipliers, moduli and dyadic pieces costs at most
$NL^{O(1)}$, so the power saving suffices.
This proves the claimed distribution of \eqref{hs:roughthree}.

\begin{proof}[Proof of Proposition~\ref{prop:three}]
All triples in $T_3$ give exactly $6/3=2$ in $F_x$, since
no block can be empty and every one of the three primes has
exponent above $v(t)-2x>c$.
The repeated-prime errors cost $O(N^{1-c+o(1)})$ as before.
In all other terms with three nontrivial blocks, refine each block
into its constituent primes. There are at most $1/c$ positions,
grouped into the original three blocks, and at least one block
contains two or more. The original multiplicities are bounded.
Use labeled prime slots within each block and divide by their
permutation factorials.

When $t$ is central, take the first central subset or its
complement of exponent at most $1/2-\eta$ as short input, in
a fixed order of the labeled subsets. Put aside just the central
terms for which no such choice exists. They are dominated by a
fixed multiple of $G$.

For a noncentral refinement fix any block with at least two
primes. Its smallest prime has size
$s<x/2<v(t)-2x$ for large $N$, since $x\le.3999<2/5$.
Let $u_1,u_2,u_3$ be the block sizes, with that prime in the
first block. Adding it to either other block preserves size
below $x$. Indeed the enlarged size is strictly less than
$x+v(t)-2x=v(t)-x$ and a subset size in $[x,v(t)-x]$
would be central. Thus
\begin{equation}
 u_1<x,\qquad u_2+s<x,\qquad u_3+s<x,
 \qquad s<(3x-v(t))/2<1/2-x
\end{equation}
for sufficiently large $N$. The bound for $s$ follows by adding
the three inequalities and using $5x\le1.9995<2-\epsilon_N\le1+v(t)$. To select a
short prime independently of the modulus, take the first slot
of size $\le 1/2-x$ in a fixed order of the prime slots.
For each nonempty subset the relevant walls have exponents
$x$, $1/2-\eta$ and $1/2-x$, including the tests on the three
original blocks. As in the large-mark argument a partition of
ratio $1+L^{-B}$ and the bound for integers near these walls allow
each decision to depend only on the box in the discrepancy proof.
Siegel--Walfisz and the bilinear
estimate now remove every one of these terms in discrepancy.

Here the exact identities and the estimates in discrepancy can be
kept separate. Put
\begin{equation}
 D_\eta(t)=\mu^2(t)F_x(t)
 \mathbf1_{\{t\ {\rm central\ with\ no\ central\ side\ of\ size}\ \le1/2-\eta\}} .
\end{equation}
Every $T_3$ triple is noncentral. Removing precisely the processed
composite refinements from $\mu^2 F_x$ leaves $C_3+D_\eta$ on the
trim, with $0\le D_\eta\ll_x G$. Repeated primes may be restored in
the separated coefficients only in the discrepancy, at cost
$O(N^{1-c+o(1)})$ by the pointwise divisor bound. For any exceptional
set of $V$ inputs in a dyadic range $t\ll N$, coefficients bounded
by fixed divisor powers cost, in absolute discrepancy,
\begin{equation}
  \ll \sqrt{NV}L^{O(1)}+
     \mathbf1_{\{N\ \mathrm{exceptional}\}}N^{\theta_3+o(1)} .
\end{equation}
Indeed use the divisors of $|N-t|$ for $t\ne N$ and count the moduli
directly otherwise. The mean costs at most a power of $L$ apart
from the input divisor bound. Each labelled tuple occupies one
half-open box, with bounded overlap of the smooth dyadic partitions.
Thus no count of fine boxes multiplies this error. This proves the
new discrepancy for the nonnegative input. By Lemma~\ref{lem:roughmass}
its mass is $b_3+O_{x,l_0,A_*}(\eta)+o(1)$ in input units.
If $M$ counts the prescribed marks, $J_{\rm res}$
is the exact residual roughness indicator and $J_3^+$ is the
upper polynomial at residual level $R_3$, use the pointwise bounds
\begin{equation}
  M C_3J_{\rm res}
     \le M(C_3+D_\eta)J_{\rm res}
     \le M(C_3+D_\eta)J_3^+ .
\end{equation}
The nonnegative input is formed before inserting the sieve polynomial.
At fixed positive residual the additional mass costs
$O_{x,l_0,A_*}(\eta)+o(1)$ in the normalized bound. Send $\eta$ to zero
in the same order as before. Since $U_3\ge U_1$, replacing the true
mass of $C_3$ by $B_3$ still has the required sign. This proves
the asserted change to \eqref{hs:upper}.
\end{proof}

\begin{remark}\label{rem:second}
For a check that avoids one of the upper-sieve integrations, one
can replace $.530$ by $.533$ throughout this section. The three
exponent tests in the proof of \eqref{hs:three} become
\begin{align}
 .000025+1.5(.533)+.4001/2 &= .999575 < .9997,\\
 .00002+1.25(.533)&=.66627<2(.9997)/3,\\
 .00003+1.75(.533)&=.93278<.9997 .
\end{align}
Thus $\sigma=.00008$ still leaves room for the $N^{o(1)}$ factors.
All assignments are inherited from the strong level $T$ just as
before, and $\kappa\theta_3+\omega_0<.533$ at the new endpoint.
The cutoffs on the three blocks and on the short factors are
unchanged. This second calculation will use only the singleton
boxes of the same specified range. Neither level applies to arbitrary
prime discrepancies.
\end{remark}

\section{The least remaining prime at ranks two and three}\label{sec:lowgain}
Define $V_+(R,b)=4\bar F(R/b)/b$ and $V_-(R,b)=4\bar f(R/b)/b$
with the conventions of Section~\ref{sec:highswitch}.
These are the upper and lower densities for a residual sieve to cutoff $b$
at level $R$. The additional estimates in this section are unnecessary
for the comparison at $1.5997$.

\subsection{The contributions of pairs and triples}
We keep the $527$ amplitudes for the low labels and the contributions
of ranks zero, one, four and five in Appendix~\ref{sec:ldetail}.
At ranks two and three we use the trapezoid and interpolation bounds
of Appendix B.2 with $M=25000$ and scale $10^{16}$.
The 79 pairs use 600 subintervals per band and the 179 triples use
55. In each case use $24$ equal subintervals of $[a/2,a]$ for the
extra least prime, with $a=1/18$. The respective integer denominators
for marked endpoints are $54\cdot600\cdot128$ and
$54\cdot55\cdot256$.

Start with the same options as in the earlier rank-three check,
including the interval unions at an extra fourth mark. Test some
larger total levels using the intervals just proved. Here
$z$ is the minimum of the current cutoff and $(T-s)/k$ with $k=3$
for odd rank and $k=2$ for even rank, counting the extra prime
when present. All odd-rank upper applications here have only the
upper polynomial, with no compensation term of the large-mark type.
The units for the new interval test are 24 times finer than the
marked units. For $C>\delta>0$ in the additional test on $C$ it
suffices to try the largest integer $j$ satisfying the left strict
inequality, as its right endpoint increases with $j$. When
$8\delta\ge3z$ there is no forbidden interval. At $\delta=0<C$
omit this test. The two endpoints reached from $0$ and $1/2$
are extended using only intersecting intervals. A successful test
therefore certifies coverage even if some trials are skipped.

The new trials bisect a search interval ending at $5/8$, starting
no lower than $5/8-1/26$ or the current total level. A larger level
is used only after a successful test, so monotonicity of the search
predicate is unnecessary. Use at most six trials on a parent and
five or four on a child of a pair or triple, respectively.
A child trial may start above the old child residual, at $R-u$ for
a parent residual $R$ and an additional-prime interval $[u,v]$.
If this starting value is never improved, the inherited level
$R-t$ at an actual extra prime of size $t$ is used. No newly
tested bound is claimed from the starting value alone.
Use the least-prime gains of Appendix B.1,
taking the maximum with $-66$ at odd rank only after computing
the sieve contribution with its credit. When the parent's
new interval test uses $z\le R/3$, continuations from that test
are needed only up to $t=R/3$ since the lower bound is zero above
that point. The remaining cutoff choices are those of Appendix B.1.

An admissible level at a fixed cutoff continues to work at any
smaller cutoff by restricting the lists of positions. A residual
level $R_c$ proved for an additional mark of size $v$ works as a
lower bound on the available residual for every smaller such mark,
with the cutoff also decreased. Indeed the same prime positions
are assigned to the same modulus groups. Decreasing a size reduces
all weak left sides, with a zero derivative allowed. In the direct
prime estimates the same factorization limits and the same
designated subset may likewise be kept. In particular the new
upper-only restriction uses $z=\min(v,R_c/3)$ throughout. Decreasing
the requested residual can only shrink the set of upper-polynomial
lists, so this also suffices on $[u,v]$ for $R_c+u-t$.

\subsection{The adaptive pair estimate}
Fix a parent box. Put $b_0=a/2<\cdots<b_{24}=a$ and write
$R_i$ for a certified parent residual at cutoff $b_i$, with
$R_i\ge R_{i+1}$ and $R_{24}>2a$. For $u=b_{i-1}$ and
$v=b_i$, let $T_i$ be the maximum of $R_i$ and $R_c+u$
over actually certified child residuals $R_c$ at $v$.
A trial initialized at $R_i-u$ which never improves it contributes
only the inherited value $T_i=R_i$ unless another certified child
bound is already larger. For $u\le t\le v$ the inherited estimate
works because $2t\le2a<R_i$. A child estimate works since
$R_c+u-t\le R_c$. Thus the upper child can use $T_i-t$.

The exact least-prime decomposition from $b_j$ to $a$ (Buchstab's identity, \cite[Lemma~3.8]{Ford}) gives a
lower density at least
\begin{equation}
 V_-(R_j,b_j)-\sum_{i=j+1}^{24}
    \int_{b_{i-1}}^{b_i} V_+(T_i-t,t)\,\frac{dt}{t}
 =
 V_-(R_j,b_j)-\sum_{i=j+1}^{24}
       \bigl(V_-(T_i,b_{i-1})-V_-(T_i,b_i)\bigr).
\end{equation}
Here $T_i>2b_i$. All choices are fixed on a parent box before
summing the primes. For a subinterval $[l,h')$ use extra-mark
endpoint $h'$, roughness cutoff $l$, and residual $T_i-h'$.
An overcount from two further distinct primes in that subinterval
is $O(\log^2(h'/l))+o(1)$ in normalized units by
Lemma~\ref{lem:collisions} below. The sum of these errors tends to zero on refining after the
large-$N$ limit. One takes the maximum over $j$ and the separate
estimate from the old parent level. The common factor $1/\kappa$
disappears as in Appendix A. For an odd parent using the upper-only test,
we set the inherited lower bound to zero for $3t\ge R$. On the
finite subdivision use it only if $3h'<R$, as detailed in
Appendix~B.1. The exposed endpoint and all later sizes are then
below $R/3$, so the same assignment applies to both the lower
child and its auxiliary upper polynomial. An independently certified
improvement may also be used where the inherited bound is zero.
\subsection{Two primes in the same subinterval}
\begin{lemma}\label{lem:collisions}
Take $a/2\le l<h'\le a$ and $.99<\kappa<1$. In the exact
least-prime decomposition with roughness cutoff $N^{\kappa l}$,
the excess from counting distinct choices of the extra prime
in $[N^{\kappa l},N^{\kappa h'})$ satisfies
\begin{equation}
 \mathrm{excess}\ll \delta_I H_N\bigl(\log^2(h'/l)+o(1)\bigr)
\end{equation}
uniformly in $I$ for each fixed subinterval. This includes the
bounded multiplicity of the prescribed marks.
\end{lemma}
\begin{proof}
If the number of eligible primes is $j\ge1$, the excess $j-1$
is at most the number of ordered distinct pairs. Suppose two distinct primes $r,s$
occur in the interval $[N^{\kappa l},N^{\kappa h'})$. In any
such term $N-p=rsn$ with $n$ free of primes below $N^{\kappa l}$.
The prime $p$ is in the trimmed interval. The old marks have
bounded multiplicity. Primes $p\mid N$ may first be discarded.
For $z=N^{.01}$ the integer $n(N-rsn)$ therefore has no
prime divisor below $z$. The possible $n$ lie in an interval of
length $Y=\delta_I N/(rs)$. The number $\nu(\ell)$ of forbidden
residues at $\ell<z$ is one when $\ell\mid N$, two otherwise,
since $r,s>z$. In particular $\nu(2)=1$.

For the general Selberg quadratic form and its minimizing weights,
see Selberg \cite[p.~288, (8)--(10)]{Sel} and Ford
\cite[(4.4) and Theorem~4.1]{Ford}.

For completeness, write $P(y)=\prod_{\ell<y}\ell$, with prime
indices, $g(\ell)=\nu(\ell)/\ell$ and
$b(\ell)=g(\ell)/(1-g(\ell))$, extended multiplicatively to
squarefree numbers. The Selberg upper bound is
\begin{equation}
 \frac{Y}{G(z)}+O(z^2(\log z)^2),\qquad
 G(z)=\sum_{d<z,\ d\mid P(z)} b(d).
\end{equation}
Indeed, set $f(n)=n(N-rsn)$. The square of
$\sum_{d\mid f(n),\, d<z,\,d\mid P(z)}\lambda_d$, with coefficients
\begin{equation}
 \lambda_d=\frac{\mu(d)}{G(z)}
 \prod_{\ell\mid d}(1-g(\ell))^{-1}
 \sum_{m<z/d,\ m\mid P(z),\ (m,d)=1}b(m)
 \qquad(d<z,\ d\mid P(z))
\end{equation}
majorizes the sifted indicator. Here $\lambda_1=1$ and
$|\lambda_d|\le1$ by summing over all divisors of $d$
in $G(z)$. For squarefree $u\mid P(z)$ the Chinese remainder
theorem gives $Yg(u)+O(\nu(u))$ integers with $u\mid f(n)$,
where $\nu$ is extended multiplicatively. In the main quadratic form insert
$g([d,e])=g(d)g(e)\sum_{k\mid(d,e)}1/b(k)$.
On the support of the weights,
\begin{equation*}\tag{5.4a}
 \lambda_d g(d)=\frac{1}{G(z)}
 \sum_{\substack{j<z,\ j\mid P(z)\\d\mid j}}
 \mu(j/d)\mu(j)b(j).
\end{equation*}
For $k<z$, $k\mid P(z)$, summing over $d$ with $k\mid d$ leaves
only $j=k$, since $\sum_{k\mid d\mid j}\mu(j/d)=\mathbf1_{j=k}$.
The form is therefore
\begin{equation}
 \sum_{d,e}\lambda_d\lambda_e g([d,e])
 =\sum_{\substack{k<z\\k\mid P(z)}}\frac{1}{b(k)}
   \left(\frac{\mu(k)b(k)}{G(z)}\right)^2=\frac1{G(z)}.
\end{equation}
Each counting error is bounded by
$\nu([d,e])\le\tau(d)\tau(e)$, giving the displayed remainder.

Take $y=z^{1/10}$ and give divisors of $P(y)$ probability
proportional to $b(d)$. Then by \cite[p.~49, (5)]{Mer}
\begin{equation}
 \mathbb E\log d=\sum_{\ell<y}g(\ell)\log\ell
 \le 2\log y+O(1)<\tfrac12\log z .
\end{equation}
By Markov's inequality at least half the mass has $d<z$, so $1/G(z)\le2\prod_{\ell<y}(1-g(\ell))$.
Dividing each factor by $(1-1/\ell)^2$ and applying Mertens'
formula \cite[p.~53, (15)]{Mer} gives $1/G(z)\ll\mathfrak S(N)/L^2$. The omitted tail of the first
singular product is bounded away from zero and each omitted factor
of the second is at least one. Explicitly,
\begin{equation}
 \prod_{\ell<y}(1-g(\ell))=
 2\prod_{\ell<y}(1-1/\ell)^2
 \prod_{2<\ell<y}\left(1-\frac1{(\ell-1)^2}\right)
 \prod_{\substack{2<\ell<y\\\ell\mid N}}\frac{\ell-1}{\ell-2}.
\end{equation}
Since $Y\ge\delta_I N^{8/9}$ and $\mathfrak S(N)\gg1$, we have
\begin{equation*}\tag{5.7a}
 \frac{z^2(\log z)^2}{\delta_I H_N/(rs)}
 \ll N^{.02-8/9}L^{A_*+4}=o(1)
\end{equation*}
uniformly in $r,s,I$. Thus the error can be absorbed before
summing the bound $O(\delta_I H_N/(rs))$ over pairs. We use
\begin{equation}
 \sum_{N^{\kappa l}\le r<N^{\kappa h'}}\frac1r
   =\log(h'/l)+o(1)
\end{equation}
over primes $r$ by Mertens' formula \cite[p.~52, (13)]{Mer}. This proves the lemma. For a subdivision of
$[a/2,a]$ the sum of the squared logarithmic widths is at most
$\log 2$ times their maximum, tending to zero under refinement.
\end{proof}
\section{Evaluation of the signed sum and the subtractions}\label{sec:numbers}
\subsection{High labels}
For a list of length $n=1,2,3$, let $m_n=8000,160,32$, respectively,
and $d=432m_n$. We use boxes of side
$8/d$. Thus a high interval is divided into $m_n/8$ parts and
a low interval into $m_n$ parts. Use the right endpoints $e_i$
in descending order in Section~\ref{sec:highswitch}.
Their largest possible value is $185/432<3/7$.
The prefix levels are tried with strict trailing tests. In addition,
we test $\lfloor dj/4000\rfloor/d$ in descending
order from $j=2500$ to $2416$ while an improvement is possible.
Accept a trial only with full coverage in Section~\ref{sec:continuation}
for the two ranges required by a high mark. Both signs are needed
here, so the cutoff used in the continuation is
$\min(a,(T-\sum e_i)/2)$ throughout. The integer tests use units $1/(24d)$.
A level valid at the upper corner suffices throughout a box because
the capacity inequalities are monotone in each placed size.
The prime input decompositions also use the same $x=e_1$ throughout.

On singleton boxes with $x\le.3999$ use
$\theta_3=\lfloor .530d\rfloor/d$ only for the three-prime term.
This is below $T$ by the prefix rule. All other weak terms retain
$1/2$. For $x>.4$ the only even lists with this possibility have
low label $3$ and high label at most $174$, so
$\sum e_i\le207/432<1/2$. All odd boxes with total at least $1/2$
use the fallback. We use \eqref{eq:chords} and the exact rational
bounds on $B_3,B_5$, rounding each up in units of $10^{-18}$.
The normalized delay functions are enclosed as in Appendix B.2
at mesh $1/50000$, with integer scale $10^{18}$. Since $0<B_3<1$
and $g_{\rm two},B_5\ge0$, the upper cost is increased by using
upper estimates for the upper coefficients and lower estimates
for the lower coefficients. The reverse direction for the lower
estimate follows by the same signs.

For a box index $j$ with endpoints $8j/d$ and $8(j+1)/d$, set
$t=2j+1$. The mass lies between $2/t+2/(3t^3)$ and this number
plus $2/(5t^3(t^2-1))$ by the positive series for the logarithm.
Take upper masses on negative terms and lower masses on positive
ones. Sum over all labeled boxes, divide by the factorials for
equal labels, multiply by the rational amplitude and round down
per list in units of $10^{-14}$. The three resulting numerators are
\begin{equation}
 -129282175356667,\qquad 18530497379293,\qquad -975679626696.
\end{equation}
They give $-1.11727357604070$ in all. Repeating the singleton
calculation with weak level $1/2$ gives $-131144588974476$ in
integer units, a difference of $1862413617809$.

\subsection{Low labels}
The initial lower bound in Appendix B is $4.76784915666961$. Section~\ref{sec:lowgain} replaces
the two signed contributions of ranks two and three in units
of $10^{-14}$ by
\begin{equation}
  1216125745059382,\qquad -311744399626840,
\end{equation}
in place of $1215700500741562$ and $-312250879996190$.
The new low sum is $4.77716640354131$. Adding the high terms
gives the two lower bounds
\begin{equation}
  S_{\rm base}=3.65057558062891,\qquad S=3.65989282750061 .
\end{equation}
The first uses all six old low ranks. The second replaces exactly two.

\subsection{Positive angular mass}
Apply Appendix C with units $1/432$.
Use width eight except for $[144,192)$, which has width one.
Mark only labels below $185$. The first evaluation uses the degree-seven geometric expansion on these intervals.
The second enumerates coarse lists of
width $1/54$, splits labels $18$ to $23$ into eighths, and uses
the polynomial bound of Appendix C.2. Symmetries are taken
after subdivision. The two enumerations each give $141044$
nonempty cells up to null sets, with $38510$ positive.
The enclosures intersect in every rank. Their upper endpoints are
\begin{equation}
    .099439223240740413231666,\qquad .099439342424418073484100 .
\end{equation}
Use $U<.09943935$ in the main comparisons.

\subsection{Excluded pairs}
For $z_i=i/(432-i)$ and $z_{144}<b<z_{185}$ integrate over
$b/(1+b)<t<1/2$ with density $1/(t(1-t))$. This gives
\begin{equation}
 P_b=\log(1/z_{185})+\sum_{\substack{144\le i\le184\\z_{i+1}>b}}
 (1-y_{(i)})\log\frac{z_{i+1}}{\max(b,z_i)} .
\end{equation}
For each $\log h$ put $v=(h-1)/(h+1)$. Here $0\le v\le1/3$.
Use $2\sum_{j=0}^{19} v^{2j+1}/(2j+1)$ and add
$2v^{41}/(41(1-v^2))$ for an upper bound. Summing these rational bounds gives
\begin{align}
 P_{.5997}&<.46671713, & P_{.5985}&<.46832006,\\
 P_{.5983}&<.46858752, & P_{.59828}&<.46861427 .
\end{align}
Substitution in \eqref{eq:master} proves \eqref{eq:goal} and gives
the other comparisons. The margins with the displayed rounded
mass bounds satisfy
\begin{align}
 S_{\rm base}-6.44564(.09943935+.46671713)&>.00133,\\
 S-6.44564(.09943935+.46832006)&>.00032,\\
 S-6.44284(.09943935+.46858752)&>.000186,\\
 S-6.44284(.09943935+.46861427)&>.000014 .
\end{align}
No optimality of the last endpoint is asserted.

\subsection{A second estimate for the large marks}\label{sec:second}
We evaluate all 144 lists with a high label a second time. For each
assignment we first bound the largest possible trial index and then
extend the covered intervals from their initial endpoints in units of
$1/(48d)$. The admissibility conditions and the cells are unchanged.
For the mass of $[j,j+1]$ in box units we bound $\log(1+1/j)$ below
and above by the alternating Taylor polynomials of degrees eight and
seven, respectively.

For the delay functions $\mathcal F,\mathcal f$ in
Appendix~\ref{sec:ldetail}, take mesh $1/M=10^{-6}$ and
scale $W=10^{16}$. If the integrand is $Y(v)/v$, then $Y$ is
nonnegative and nondecreasing by the integral equations.
On a mesh interval of index $j\ge1$ the increment lies between
\begin{equation}
 \frac{Y(j/M)}{j+1}
 \quad\text{and}\quad
 \frac{Y((j+1)/M)}{j}.
\end{equation}
Use the previously computed lower and upper values, rounding
outwards after scaling by $W$. The unit delay ensures that the
required nodes have already been computed. Between nodes use the
two neighboring bounds. This gives a separate check without the
trapezoid or interpolation errors used in the first calculation.
With the same low sum and the rounded pair and angular costs,
the resulting lower bounds for the high sum $S_h$ and comparison
margin $\mathcal M$ at $b=.5983$ are
\begin{align}
 \theta_3=.530,\ K=6.44284:\quad
 &S_h\ge -1.11727429124428,\qquad \mathcal M>.00018587,\\
 \theta_3=.533,\ K_0=6.44564:\quad
 &S_h\ge -1.11584736630681,\qquad \mathcal M>.00002232 .
\end{align}
Here the indicated levels are rounded down on the grid and applied
only where permitted in Section~\ref{sec:betterT3}. The second
comparison omits the sixth saving and the extra fifth range.
It shares the small-mark, angular and analytic inputs with the first.
The first angular integration gives the sharper $U<.099439224$.
Using this with the second evaluation of $S_h$ at $.530$ gives
a further check of both constants. With $K=6.44284$ and
$S'=4.77716640354131-1.11727429124428$ one has
\begin{align}
 S'-K(.099439224+.46858752)&=.00018668498407,\\
 S'-K(.099439224+.46861427)&=.00001433901407 .
\end{align}
This computation uses the same low labels and upper sieve.

\section{The complete-product coefficient}\label{sec:up-audit}
We derive a coefficient for \eqref{upp} from the sieve of Liu
\cite{L}. The calculation uses the defining integrals in place of the
numerical estimates in \cite[Lemma 32.1 and Proposition 32.4]{L}.
The details of the integrations are given in Appendix~\ref{sec:udetail}.

\subsection{The upper sieve}
Put $H=5/8$, $\rho=.19998$, $T_*=100000/161871$ and $e=1/480000$.
For the auxiliary exponents in decreasing order use
$S_j=\sum_{i\le j}t_i$ and $d\omega_j=\prod_{i\le j}dt_i/t_i$.
These variables are separate from the factors of $N-p$.
The literal recurrence at lower cutoff $h$ has value zero on
an omitted prefix and value
\begin{equation}
 A_h(\mathbf t)=h^{-1}-\int_h^w A_h(\mathbf t,u)\,\frac{du}{u}
\end{equation}
otherwise, with $w$ the last size or the first cutoff at the root.
Every first omission has odd rank. The root normalization is
$2e^{-\gamma}A_h(\varnothing)$.
A gain of $v$ in an odd value divided by $2e^\gamma$ therefore
reduces the root coefficient by $4v$ per unit of prefix measure.
This comparison uses the sign of the whole path from the root.

Take the rule of \cite[Section 7.1]{L}, including its low option at rank three when its conditions hold. By \cite[Theorem 7.3 and Lemmas 8.1, 12.1]{L},
\begin{equation}
 K_{\rm act}
 \le K[T_*]+J(T_*)+I_4-H_3-H_4-H_5-H_6.
\end{equation}
Here the first-failure charge $J(T_*)$ is for the rule in which an
eligible high level is truncated to $T_*$. The truncation is made
after testing eligibility. In $I_4$ a box may contain triples retained
only by the low option. In that case the fourth lower level is capped
as in \cite[Lemma 12.4]{L} and the ordinary fifth removals are withheld.
The fifth intervals that remain eligible for removal are merged
before their charges are subtracted. The calculation for $t_4\ge.006$
is enlarged by $5\cdot10^{-18}$ using \cite[Lemma 12.2]{L}.
There is no further low-option saving.

\subsection{Successive high levels}
For $r=2,\ldots,6$ use the rule $A_r$ of \cite[Section 8.1]{L}.
After depth $r$ it freezes the latest high choice if one exists.
Otherwise it truncates the first later high choice to $T_*$ and
freezes it. Thus $H_r=K(A_{r-1})-K(A_r)$ for $3\le r\le6$.
At an update to level $v$ write $u$ for the preceding high level,
or $T_*$ at a first update. With the normalized linear sieve functions
$\bar G_r=\bar f$ at odd ranks and $\bar G_r=\bar F$ at even ranks,
the density of the difference with respect to $d\omega_r$ is
\begin{equation}
 \frac{4(-1)^{r+1}}{t_r}
 \left(\bar G_r((v-S_r)/t_r)-\bar G_r((u-S_r)/t_r)\right).
\end{equation}
At odd rank the old value vanishes when its cube fails.
At even rank the preceding odd test ensures $u-S_r\ge t_r$.
Each difference is nonnegative. Coincident projections on the first
few sizes cause no duplication because the two endpoints of the
level difference change with the rank.

At rank three the radial intervals have a common right endpoint, so
their union has length equal to the largest of their lengths.
At ranks four and five we keep the old level on every failed test and
retain only the larger passing level on the complementary part.
At five, in particular, the fourth level is updated before charging
the fifth increase. The two delay ranges $[2,4]$ and $[4,6]$
intersect only on a null boundary. The positive simplex estimates
are applied to these clipped differences. Discarding an unpriced
simplex or using just the first delay range gives a lower bound.

\subsection{Sixth level}
To reach the sixth level we require both
odd cubes to pass at a third choice below $T_*$. When the low option
is conditional, the fifth cube is also required to be below the third
throughout the box. If the ordinary choice already retains the third
term, it therefore suffices for the fifth. An intervening high choice
can only help. In particular all full squares through six are below
$T_*$, by ordering and $3\rho<T_*$.

For $a_j=.617800+.000900j$, $0\le j\le 8$, put
\begin{equation}
 c(p)=\min((1+p)/2,1-3p/2)-e,\qquad
 h_j(p)=[c(p)-a_j]_+-[c(p)-a_{j+1}]_+ .
\end{equation}
All levels charged are above $T_*$. A previous competitor can be
padded to five digits with zeros. Each padded square is a full
square. For an original zero digit at $i$ the complementary
square is
\begin{equation}
 \sum_{\ell<i}t_\ell+2t_i+
              \sum_{\ell>i,\ a_\ell^{\rm dig}>0}t_\ell ,
\end{equation}
where $a_\ell^{\rm dig}$ denotes the digit.
Through five its maximum drops by at most $6/1000$ from the
upper corner. The old filter uses that allowance with the cap $H$.
The mass filters are conservative since $c(p)>T_*$ implies
$.235<p<.255$. A new competitor must have positive last digit
and complementary squares at most $.617775$ throughout.
Thus for each bin the gain in length dominates
\begin{equation}
 [M-B]_+,\qquad
 M=\max_{\rm new}h_j(p),\qquad B=\sum_{\rm old}h_j(p),
\end{equation}
with empty maximum zero. Charging all potential earlier choices
can only decrease this bound.

Within an equal-index group the largest upper-corner square at a
zero digit occurs at its last zero and depends only on the counts.
The two pattern families are therefore invariant under joint
permutation of sizes and digits in the group. It is $[M-B]_+$
that is symmetric. Integrate it on the unordered box with the
multiplicity factorial divisor, then use
\begin{equation}
 {\mathbb E}[M-B]_+\ge
 \left[\max_{\rm new}{\mathbb E}h_j(p)
                   -\sum_{\rm old}{\mathbb E}h_j(p)\right]_+ .
\end{equation}
A single placement need not have its unordered mean on the
ordered box. The individual new means are rounded down, the old
ones up. Saturation at $10^9$ in the latter sum is harmless, as
each bin has at most $18\,000\,000$ units of new length.
The factor $D_0(s)=-s^2\bar F'(s)$ is nonincreasing.
Using its lower bound at the largest argument and an upper bound
for $(H-S_6)^2\prod_i t_i$ permits multiplying by the mean length.
The $10^{-18}$ scale is consistent with a volume
$2^5/(2000^6\Pi)$, length unit $1/(2000\cdot10^7)$ and
derivative unit $10^{-8}$, where $\Pi$ is the multiplicity divisor.

\subsection{Changes to the whole rule}
We add a retained part only to
a previously omitted triple. Every possible former choice,
including the low switch, is tested with a lower corner for
required sizes and an upper bound for the candidate level.
Such an omission had no descendants. The interval and partition
tests compete for a single fourth level. The decision on the
triple uses the positive part of the pointwise minorant in
Appendix D.3. Averaging the correction at fixed third size
is justified by convexity only after this decision.
All successful fourth levels exceed the upper total. The new triple
is admissible by deletion from its fourth extensions. The small
fourth interval uses the separate singleton construction of
\cite[Section 27.3]{L}. These additions use $t_1\le\rho$.

For $\rho<t_1\le.203$ we first take
the successive changes $G_2,G_3,G_4$ of \cite[Lemmas 22.4, 30.2]{L}.
The change $V_3$ requires the third cube at the lower corner to
be at least the upper bound for every old third level. The terms
$V_4,V_5$ require the upper cube to be below $(1+d)/2$ at the
right first endpoint $d$. Thus $V_3$ is disjoint from both.
The fourth improvement starts above the old fourth upper bound.
For the fifth, the fourth bound is computed anew on the fifth grid.
For any subset with selected sum $q$ and complementary mass $b$,
its former interval $[q,c-b]$ is contained in
$[q^-,c^+-b^-]$ using lower masses and the upper digit bound.
A digit two on $d$ cannot occur since $2d>2/7$. A digit sum
with level above $(1+d)/2$ is below $(1-d)/3<2/7$.
By \cite[Lemma 30.5]{L} any failure of the enlarged covering test
bounds each preceding level from above, even when a fourth grid
wall crosses the fifth box. The bisection keeps its upper end $P$.
The fifth charge starts at $\max(P,d+Y+Z+W+3V)$ in the notation of
Appendix D.3. Hence only a further increase is priced. The shift to the actual
first size adds at most $.0005$ to the residual, as allowed in each
derivative estimate. The missing second sizes and all eleven first
intervals are accounted for by the single chord sum of \cite[Section 23]{L}
with its nonnegative slope contribution dropped.

\subsection{Rounded comparison}
The following bounds suffice, all taken in the unfavorable direction.
\begin{equation}
\begin{aligned}
 K[T_*]+J(T_*)+I_4-H_3-H_4
 &<6.486990902+.006629936+.005978432\\
 &\hspace{9mm}-.020093104-.013043102=6.466463064,\\
 H_5([2,4])&>.009258805,\\
 H_5([2,4])+H_5([4,6])&>.009865310,\qquad H_6>.002191181,\\
 \Delta_{\le\rho}+\Delta_{>\rho}
 &\ge .005455972676950132+.00611187495717\\
 &>.011567847 .
\end{aligned}
\end{equation}
For the limiting coefficient with the first cutoff $.203$ and
arbitrary odd omissions this gives, respectively,
\begin{equation}
 \begin{aligned}
 6.466463064-.009258805-.011567847&=6.445636412<6.44564,\\
 6.466463064-.009865310-.002191181-.011567847
 &=6.442838726<6.44284 .
 \end{aligned}
\end{equation}
The first line omits the sixth saving. The second uses the lower bound
for $H_6$ proved in Appendix D.2.

\subsection{Finite realization and transfer}
We justify using either strict comparison.
Use the partition condition of \cite[Section 6.1]{L} with condition (6.1) of that paper alone.
For the old rule use \cite[Proposition 17.5 and Lemma 6.5]{L}.
For the changes use \cite[Lemmas 22.2, 22.3, 28.1, 29.3,
30.2--30.6]{L}. The tests allow one- or two-variable completion or
a selected exponent strictly between zero and $1/2$. The extra
endpoint $1/2$ of \cite[Section 25]{L} is never used.
All retained totals are at most $H$. The first cutoff satisfies
$3(.203)<.61795$ and $2(.203)<.41$.

One may work directly with the literal rules just described.
The comparison below $\rho$ changes only triples on finitely many
boxes away from zero. On these the fourth residual has a uniform
positive lower bound, by the finite strict tests and the singleton
bound. The limit of the difference follows from \cite[Lemmas 7.2,
27.2]{L} by the integrable Dickman bound near zero.
For the new first interval, one may retain a first position only
when its literal value is positive, using the zero option otherwise.
This positive part is at most $1/t_1$ by the literal recurrence
(the even values are at least $1/w$ and odd values at most $1/w$
by backward induction). Fatou's lemma gives the lower chord saving
on integration. Equivalently use \cite[(19.1)]{L} for the optimum.
The first upper bound thus applies to the upper limit of the
corresponding finite costs, and likewise for the second.
There is no need to attain any optimal infinite rule.

If $K$ denotes the chosen rounded coefficient, choose a common
auxiliary contraction $\lambda<1$ sufficiently close to one that
division of the limiting cost by $\lambda$ still leaves strict
room below $K$. Apply \cite[Proposition 6.4]{L} for this fixed
contraction. Its margins are independent of the retained depth.
Choose a small support exponent $\omega$ within these margins,
then a small fixed $h$, then the nominal mesh, then large $N$.
For each eligible prime $q$ in $[N^{\lambda h},N^{.203\lambda})$,
draw its nominal exponent independently in the mesh cell of
$(\log_N q)/\lambda$ with normalized measure $dt/t$. Use the
same draw at every occurrence of the prime and average the
resulting coefficients as in \cite[Proposition 16.9]{L0}.
First omissions are odd, so grouping the omitted terms by their
first missing prefix gives a nonpositive sum. Multiplying by the
small-prime indicator and replacing it by the upper or lower
polynomial of \cite[(6.7)]{L0} according to sign preserves the upper
inequality. This gives coefficients $\lambda_d$ supported on
$(d,N)=1$, $d\le N^{.64}$. The density computation of
\cite[Proposition 16.9]{L0} gives, with $C_N=\mathfrak S(N)/2$,
\begin{equation}
 \frac{\log N}{C_N}\sum_d\frac{\lambda_d}{\varphi(d)}
  =\frac{2e^{-\gamma}A_h(\varnothing)}{\lambda}
   +O\!\left(h^{-2}\exp(-c m_0\log m_0)\right)+o(1),
 \qquad m_0=\left\lfloor\frac{\omega}{8\lambda h}\right\rfloor ,
\end{equation}
for some $c>0$. The error can be made smaller than the slack.
Grouping modulus factors for a given input length affects only
the proof of discrepancy. Exchangeability supplies the reciprocal
multinomial coefficient. Removal of cross-group coincidences costs
$O((N+N^{.64})N^{-\lambda h+o(1)})$ only in that discrepancy.
The one-sided inequality and the density retain all distinctness
restrictions. The input theorem in \cite[Proposition 6.4]{L} is
\cite[Proposition 7.1]{DL}, with the two factorizations given by the
digits and the inner coefficient independent of the outer group.
The modulus factors outside that group are rough since their
primes exceed $N^{\lambda h}$. For the input roughness and
small-character estimates one uses the order-three identities
of \cite[Sections 4.3 and 6.3]{L} (see Heath-Brown \cite[Lemma~1]{HB}). The bound of $108$ variables there
covers $2\le k\le18$.

We give the passage to a moving interval, following the proof of
\cite[Proposition 16.10]{L0}. In that proof we use the coefficients
just constructed. Take $w$ as in \eqref{eq:loc}. For $p=N-m$
on the support we have $p\ge N/L^{B_I}>N^{.203\lambda}$,
so the pointwise upper sieve applies.

Index the primes $\ell_1,\ldots,\ell_k$ separately and include the
ordering and the lower cutoff in $F$, extending it by zero.
Just one permutation of a tuple of distinct primes contributes.
Equivalently, sum the weight over all permutations and divide by $k!$. Tuples
with a repeated prime above $N^{.055}$ contribute $O_k(N^{1-.055})$
by summing multiples of its square. Put $m=\prod_i\ell_i$ and
$u_i=\log\ell_i/\log m$. For any fixed $\varepsilon_1>0$,
\cite[Lemma 4.3]{L0} gives a nonnegative smooth majorant $V^+(u)$
of $F((\log_N m)u)$ on the trim, supported on $\min u_i>.04125$,
with
\begin{equation}
 \mathcal A(V^+)\le \mathcal A(F_-)+\varepsilon_1,\qquad
 \mathcal A(V)=\int_{\substack{u_i>0\\\sum u_i=1}}
       V(u)\frac{du_1\cdots du_{k-1}}{\prod_i u_i}.
\end{equation}
Indeed $1-O_{A_*}(\log L/L)\le\log_N m<1$ uniformly. A wall containing
the simplex is decided by the inward trace, and each other wall
costs arbitrarily little on thickening within the support.
The majorant is fixed independently of $N,I$.

Set $\Psi_I=w(1-m/N)V^+(u)$. Every prime in this product
exceeds $N^{.035}$. For any fixed number of Euler derivatives on
dyadic pieces the cost is a fixed power of $L$, uniformly in $I$,
since $\|w^{(j)}\|_\infty\ll_j L^{B_I j}$.
The product of the lengths satisfies
$N/L^{B_I}\ll X\ll N$, so changing the logarithmic scale costs
$O_{A_*}(\log L/L)$ in the exponents. These are precisely the smooth
weights of \cite[Section 16.5]{L0} covered by
\cite[Section 4.3 and Proposition 6.4]{L}. For any fixed $E>A_*+2$
the resulting discrepancy bound gives
\begin{equation}
 \sum_{\boldsymbol\ell}\Psi_I\Pt(N-m)
 \le \sum_{\boldsymbol\ell}\Psi_I
        \sum_{(d,m)=1}\frac{\lambda_d}{\varphi(d)}
       +O_E(NL^{-E}).
\end{equation}
Since the coefficients are bounded at fixed sieve parameters, the
inner sum differs from $D_\lambda=\sum_d\lambda_d/\varphi(d)$ by
\begin{equation}
 O\left(\sum_{\ell\mid m,\ \ell\ {\rm prime}}
          \frac{1}{\ell-1}\sum_{r\le N}\frac{1}{\varphi(r)}\right)
     =O(LN^{-.035}).
\end{equation}
There are $O_k(N)$ tuples, so both errors are $o(\delta_I H_N)$.
Use $D_\lambda<K C_N/L$ before evaluating the nonnegative mass.
The prime number theorem calculation of \cite[Lemma 4.2]{L0} gives
\begin{equation}
 \sum_{\boldsymbol\ell}\Psi_I
 =\frac{\delta_I N}{L}\bigl(\mathcal A(V^+)+o(1)\bigr).
\end{equation}
In fact successive prime replacements cost $O_E(NL^{-E})$
by partial summation, with an increased saving for the trim.
Writing $y=\prod x_i$, $u_i=\log x_i/\log y$ changes the product
measure $\prod dx_i/\log x_i$ to
$(dy/\log y)\,du_1\cdots du_{k-1}/\prod u_i$. Its radial integral
against $w(1-y/N)$ is $(1+o(1))\delta_I N/L$, uniformly also for
intervals abutting either endpoint. This proves \eqref{upp} on
letting $\varepsilon_1\downarrow0$ after the uniform limit.

The cells are fixed at each marked contraction, independent of
$\lambda$. The same estimate applies to the number of marked
selections on a fallback box. Equivalently, the unmarked primes
carry their own ordering factorial and Buchstab density. The
numerical fallback is valid since $18(6.44564)(71/125)=65.90022336<66$.

The second evaluation of the upper coefficient uses the same
geometric integrals in Appendix~\ref{sec:udetail} and combines their
rational bounds independently.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For every fixed contraction and grid, the number of marked
boxes is finite. Each lower comparison of Sections~\ref{sec:highswitch}--\ref{sec:lowgain} is
one-sided before passing to a limit. For a prescribed total loss
we may therefore divide it among the boxes and the positive cells,
including the boxes using the fallback. Fix the auxiliary parameters
to meet these individual tolerances in the order specified above
and in Appendix A.4. The cutoff \eqref{eq:loc} moves with $I$.
By Section~\ref{sec:uniform} every input error is relative to $I_wN/L$
or admits arbitrary logarithmic saving in discrepancy. The latter
errors are $o(\delta_I H_N)$ at each fixed choice of parameters.
The near-half error is $O(\eta)$ after normalization and the
least-prime error tends to zero by Lemma~\ref{lem:collisions}.
All thresholds may depend on $A_*$ and the fixed tolerances, but
none depends on the position or length of $I$ in $\mathscrI_N$.

First take the large-$N$ limit uniformly in $I$. For each fixed
least-prime subdivision and each active level, refine the residual
meshes and send the terminal cutoff exponent to zero. Then take
$\eta\downarrow0$ and $l_0\downarrow l$ where relevant. Refine
the least-prime subdivisions before removing the marked contraction.
The complete-product comparison holds at each such contraction
with independently chosen parameters. Since $0\le w\le\mathbf1_I$
and $I_w/\delta_I=1+O(L^{-6})$, \eqref{eq:master} and
Section~\ref{sec:numbers} give
\begin{equation}
\begin{aligned}
 \limL\frac{D_{.5983}(N,I)}{\delta_I H_N}
 &\ge 3.65989282750061-6.44284(.09943935+.46858752)\\
 &=.00018658838981>.000186 .
\end{aligned}
\end{equation}
This proves \eqref{eq:goal}. The comparison at $.59828$ uses
the same fixed weights and changes only the excluded-pair integral.
Indeed
\begin{equation}
 3.65989282750061-6.44284(.09943935+.46861427)=.00001424241981.
\end{equation}
Both comparisons can also be made without the numerical bound for
$H_6$. Retain both ranges of $H_5$ in Section~\ref{sec:up-audit}
and use only $H_6\ge0$. An upper bound for the coefficient is
$6.466463064-.009865310-.011567847=6.445029907$, which we round
up to $6.44504$. Take $S''=4.77716640354131-1.11584736630681$ from the calculation
at $.533$ in Section~\ref{sec:second}, with the same restrictions
on the three-prime boxes. Then
\begin{equation}
\begin{aligned}
 S''-6.44504(.09943935+.46858752)&=.00036313900970,\\
 S''-6.44504(.09943935+.46861427)&=.00019073418970.
\end{aligned}
\end{equation}
This check shares the low ranks, the angular bounds and the
upper-sieve estimates through the fifth saving.
\end{proof}
\appendix
\section{A residual level with the first mark separated}\label{level}

The argument uses the bilinear estimate of \cite[Lemma 4.1 and the proof
of Proposition 6.4]{L}, including its stated extension to a shorter input
of exponent below $1/2$, which depends on \cite[pp.~45--46]{DL}.
Use the complete boxes, terminal sieve and normalization of
\cite[Lemma 5.1]{G} for the same interval and weight \eqref{eq:loc}.
For direct prime estimates with a supremum over the endpoint,
partial summation costs at most a constant by \eqref{eq:loc}.
For a von Mangoldt weight use $w(t/N)/\log t$, of total variation
$O(1/L)$ on the support. The proper prime powers cost
$N^{1/2+o(1)}$ by the divisor bound on this support.
In all uses of an arbitrary logarithmic saving choose the final
exponent greater than $A_*+3$, after accounting for intermediate
losses as in Section~\ref{sec:uniform}.

\paragraph{Precise bilinear input.}
Write $N L^{-B_I}\ll X\ll N$ and $N_1=X^{\nu}$ with
$\nu_0\le\nu\le1/2$ for fixed $\nu_0>0$.
For $n\asymp N_1$, $m\asymp X/N_1$ take modulus-independent,
divisor-bounded $\alpha_n,\beta_m$, with
$P^-(n)\ge z_0=X^{1/(\log\log X)^3}$ on the support of $\alpha$.
Require, for all fixed $A,B>0$,
\begin{equation}
 \sum_n\alpha_n\chi(n)\ll_{A,B}N_1(\log X)^{-A}
\end{equation}
for nonprincipal primitive $\chi$ of conductor at most $(\log X)^B$.
Take four bounded dyadic modulus coefficients with lengths
$Q,R_0,U_0,D_0\ge1$, boundedly many allocations per modulus,
and primes $>z_0$ in the last three groups. Let $q,v,P$ now denote
the actual base-$X$ exponents of $Q,R_0U_0D_0,U_0D_0^2$.
If the four inequalities below hold with fixed strict margins,
the discrepancy of $\alpha*\beta$ against this modulus convolution is
$O_A(X(\log X)^{-A})$ for every $A>0$.
This is \cite[Lemma 4.1 and proof of Proposition 6.4]{L}.
In \cite[pp.~44--46, (76)--(83)]{DL} take the outer index $d=1$,
$a_1=N$ and put the $Q$ coefficient in $\gamma_{1,q'}$.
The two factorizations of the same remaining sequence are
\begin{equation}
 \lambda_{R_0}*(\lambda_{U_0}*\lambda_{D_0})
  =(\lambda_{R_0}*\lambda_{U_0})*\lambda_{D_0}.
\end{equation}
They are independent of $q'$ and both coefficient matrices have
rank at most one. Thus in the large-modulus case of Liu's proof,
the first case of Proposition 7.1 applies
with \cite[(79)]{DL}, without the extra size test for coefficients depending
on $q'$. Its input-length condition allows $N_1\ll X^{1/2}$.
The small-modulus argument of \cite[Lemma 4.1]{L} needs only a
fixed power lower bound for each input length.

To check the length margins put $t=q+v$, $f_0=\nu-q$,
$C_0=t+f_0$, $I=U_0D_0$, $J=D_0$. Choose
$0<\mu<\min(10^{-4},\nu_0)$ small enough that
\begin{equation}
 f_0\ge\mu,\quad P\le 2/7-\mu,\quad 2C_0-1-P\le-\mu,
 \quad C_0+3P/2-1\le-\mu .
\end{equation}
If $t\ge1/2-\mu/8$, then
$2\log_X I\ge P\ge2t+2f_0-1+\mu\ge11\mu/4$.
For $a_0=\max(1/4,P)$ the second test in \cite[(79)]{DL} has left side
$C_0+P/2+a_0-1\le-\mu/2$.
More explicitly the last two left sides in \cite[(79)]{DL} are
\begin{equation}
 \tfrac34P+a_0-t+B,\qquad
 \tfrac58P+a_0+\tfrac12 f_0-\tfrac12+B,\qquad
 B=\tfrac7{64}[C_0+t-4a_0]_+ .
\end{equation}
In the positive-part terms of the last two tests use
$[C_0+t-4a_0]_+\le P$ when $P\le1/4$ and $\le2-7P$ otherwise.
Together with $f_0\le P/2$ in the former case and
$f_0\le 1/2-3P/2-7\mu/8$ in the latter, these give respectively
the pairs of upper bounds
\begin{equation}
 (-9/256+\mu/8,-1/256),\qquad(-55\mu/64,-35\mu/64).
\end{equation}
Thus the loss parameter in \cite[(78)--(79)]{DL} can be $\mu/20$.
For $t<1/2-\mu/8$, grouping characters by primitive conductor
$Y<r\le2Y$ and writing the modulus as $rj$ gives the large-sieve
bound of \cite[Lemma 4.1]{L} (see also \cite[pp.~14--15]{Vau} for the character large sieve)
\begin{equation}
 \ll \varphi(j)^{-1}(\log X)^{O(1)}
 (X/Y+X^{1-\nu_0/2}+Y\sqrt X).
\end{equation}
This suffices above a large power of $\log X$. Below it the character
hypothesis applies since deleting $(n,j)>1$ removes
$O(N_1\log X/z_0)$ possible inputs, with divisor weights handled by
Cauchy's inequality. Both estimates allow the sum over $j$.
This explains the use of the source outside the initial narrower
range of its input exponent.

\paragraph{Level rule.}
Take $n\ge1$ indexed prime divisors of $N-p$ in logarithmic intervals
contained initially in $[a,1/3]$, $a>0$, with right endpoints
$e_1\ge\cdots\ge e_n$, and put $m=\sum_i e_i$. The remaining prime
divisors are to be at least $N^a$. Write $x=e_1$. Choose $1\le j\le n$
and put
\begin{equation}
 b_0=\sum_{i=2}^j e_i\le\frac18,\qquad
 z=\begin{cases}e_{j+1}& j<n,\\ a& j=n.\end{cases}
\end{equation}
One can use either of the following total levels,
\begin{equation}
 T=\frac12+b_0,\qquad
 T=\frac58-\frac{3z}{8}\quad\text{if }z\le\frac17,
\end{equation}
provided that
\begin{equation}
 m<T,\qquad \sum_{k<i} e_k+2e_i\le T\quad (j<i\le n).
\end{equation}
The additional residual level is $R=T-m$. The limiting lower bound
for the signed coefficient per $\prod_i dt_i/t_i$ in units of $I_w H_N$ is
\begin{equation}
 \begin{cases}
 0 & n\text{ even},\ R\le 2a,\\
 4\bar f(R/a)/a& n\text{ even},\ R>2a,\\
 -4/R & n\text{ odd},\ R\le 3a,\\
 -4\bar F(R/a)/a & n\text{ odd},\ R>3a .
 \end{cases}
\end{equation}
Here $\bar f=f/(2e^\gamma)$ and $\bar F=F/(2e^\gamma)$ for the linear
sieve. For equal original intervals one divides by the corresponding
factorials after summing the indexed subboxes. All logarithmic endpoints
and cutoffs, including $a$ and $R$, are first multiplied by a common
$\kappa<1$ with $\kappa\uparrow1$ at the end. The displayed coefficient
is the limit in this convention.

\subsection{Grouping the modulus}

Extend the marked list by any finite list of residual prime positions
of sizes at most $a$ satisfying the square tests at residual level $R$.
Every size $r$ following position $j$ satisfies $r\le z$ and
$S+2r\le T$, where $S$ is the mass already placed. We show that for
\begin{equation}
 0<\nu<1/2,\qquad \nu\le1/2-x\quad\text{or}\quad\nu\ge x
\end{equation}
one can assign whole positions to four factors $Q,R_0,U_0,D_0$.
Write $q$ for the mass of $Q$, $v$ for that of the other three groups
together, and $P$ for their mass with multipliers $0,1,2$, respectively.
The required weak tests are
\begin{equation}
 q\le\nu,\qquad P\le 2/7,\qquad
 \nu+v-P/2\le1/2,\qquad \nu+v+3P/2\le1 .
\end{equation}
Set
\begin{equation}
 A=\nu-q,\qquad B=1/2-\nu-v+P/2,\qquad C=1/8-P/2 .
\end{equation}
In particular $B+4C=1-\nu-v-3P/2$. Put $x$ in $Q$ if $\nu\ge x$
and otherwise in $R_0$. Put all of $b_0$ in $D_0$. At this stage
$A,B,C\ge0$ and $P=2b_0$.

For $T=1/2+b_0$ assign later positions to $Q$ or $R_0$.
Since $A+B=T-S\ge2r$, at least one accepts $r$, proving the tests.
For the second choice put $\delta_0=3z/8$. As long as $C\ge0$, maintain
$A,B\ge0$. We have $A+B+C=5/8-S\ge2r+\delta_0$. Use $Q$ if
$A\ge r$. Otherwise $B+C>r+\delta_0$. Use $R_0$ if $B\ge r$,
$D_0$ if $C\ge r$, and $U_0$ if both are at least $r/2$.
The two remaining possibilities are as follows.
\begin{itemize}
\item If $B<r/2$, use $D_0$. Then $B'=B$, $C'=C-r>\delta_0-r/2$
and $B'+4C'>4\delta_0-3B\ge0$.
\item If $C<r/2$, use $U_0$. Then $B'=B-r/2>0$,
$C'=C-r/2>\delta_0-r/2$ (since $B<r$) and
$B'+4C'=B+4C-5r/2>4\delta_0-3r/2\ge0$.
\end{itemize}
In both cases $C'>-\delta_0/3$ by $r\le z$. Once $C<0$, freeze $C$
and use $Q,R_0$ only. Their remaining capacities $A$ and $B+4C$
sum to $5/8-S+3C\ge T-S$. Thus all the tests follow, including
$P\le1/4+2\delta_0/3=1/4+z/4\le2/7$.

If $\rho\le\nu\le1/2-\rho$ for fixed $\rho>0$, contraction of the
modulus sizes by $\kappa$ gives strict margins depending only on
$\rho,\kappa$. In particular the first and third tests gain at least
$(1-\kappa)\rho$. All four left sides are nondecreasing in each assigned
size, so smaller actual sizes cause no problem. A small-prime polynomial
of support $N^\omega$ can be put wholly in $Q$, with $\omega$ sufficiently
small in terms of these margins. The tests now give (4.2) of \cite{L}
after dyadic subdivision, since the exponent errors due to dyadic lengths
and changing the logarithmic base from $N$ to $X$ with
$NL^{-B_I}\ll X\ll N$ are $O_{B_I}(\log L/L)=o(1)$ at fixed rank.

\subsection{A nonnegative approximation to the prime input}

Write $L=\log N$, $c=1/10$, and
\begin{equation}
 a_*(d)=\mathbf{1}_{d>1,\ P^-(d)>N^c}.
\end{equation}
On $1<t\le N$ the Dirichlet convolution polynomial
\begin{equation}
 B_*(t)=\sum_{k=1}^{10}\frac{(-1)^{k-1}}{k}a_*^{*k}(t)
\end{equation}
is $1/l$ for $t=p^l$, $p>N^c$ prime, and zero otherwise.
Indeed this is the formal logarithm of the Euler product over such
primes, with higher degrees vanishing in this range. The sum of the
absolute contributions at any $t$ is less than $10^{12}$, by assigning
the at most ten prime factors with multiplicities to ordered slots.

Fix $0<\eta<10^{-3}$. Use nonnegative smooth dyadic partitions of unity
in the factors $d_i$ of each convolution, with parameters $D_i$ and
$d_i\asymp D_i$. On products meeting the support of $w(t/N)$ put
$X=\prod_iD_i$, so $N L^{-B_I}\ll X\ll N$ and $\lambda_i=\log_X D_i$. Thus $\sum_i\lambda_i=1$
and $\lambda_i\ge c-o(1)$. Remove every dyadic tuple having a nonempty
proper subset of the $\lambda_i$ with sum within $\eta$ of $1/2$.
Write $B_1$ for the retained sum. Take a smooth $0\le W\le1$ equal
to one throughout $[N^{1/2-2\eta},N^{1/2+2\eta}]$, supported on twice
that range at the upper end and half at the lower end, with
$y^i W^{(i)}(y)\ll_i1$. Define
\begin{equation}
 G=10^{12}\big((a_*W)*a_*\big),\qquad B_+=B_1+G .
\end{equation}
On the support of $w$ the error $|B_*-B_1|$ is bounded by $G$ for
sufficiently large $N$. The product of a removed subset belongs to the
indicated interval and the complement is a nontrivial rough integer.
Consequently, with $E$ the indicator of proper prime powers,
\begin{equation}
 0\le \mathbf{1}_{\mathbb P}\le B_+\le \mathbf{1}_{\mathbb P}+2G+E.
\end{equation}
All these inputs are bounded by absolute constants there.
The constant $10^{12}$ in the definition of $G$ is fixed.
Lemma~\ref{lem:roughmass} gives
\begin{equation}
 \sum_t w(t/N)G(t)\ll_{A_*,c}(\eta+L^{-1})I_w N/L.
\end{equation}
The implied constant is independent of $\eta$ and $I$.

For each retained tuple there is either a single factor of exponent
greater than $2/3$, or a nonempty subset of exponent
$\nu\in[0.09,1/2-\eta]$ with $\nu\le1/2-x$ or $\nu\ge x$.
Indeed use any single exponent at most $1/2-x$ first. If none exists,
any pair has sum greater than $1-2x\ge x$. For at least four factors
use the two smallest, whose sum is at most $1/2$. For three factors
use the largest if below $1/2$ (it is at least $1/3$), and otherwise
use the other two. For two factors use the smaller if it is at least
$x$. If it is less than $x$, the other exceeds $1-x\ge2/3$.
The case of one factor is immediate. The removal of the near-half
tuples ensures the claimed gap in every subset case.

\subsection{Discrepancy for the two nonnegative inputs}

For $H=B_+$ or $G$ we claim, for each fixed retained modulus pattern
of the preceding sieve and any $A_0>0$,
\begin{equation}
 \sum_{(\ell,N)=1}\Lambda_\ell\sum_t w(t/N)H(t)
 \left(\mathbf{1}_{t\equiv N\bmod\ell}
       -\frac{\mathbf{1}_{(t,\ell)=1}}{\varphi(\ell)}\right)
 \ll_{A_0}N L^{-A_0}.
\end{equation}
Here $\Lambda$ is the convolution of the indexed prime positions
with the terminal polynomial. At a fixed positive lower exponent $h$
for the rough positions their number is bounded. As in
\cite[Section 4.3]{L} and \cite[Lemma 5.1]{G}, extend the distinct
positions to the full convolution for discrepancy only. With modulus
bound $D_*\le N^{0.64}$, terms with a repeated prime $\ge N^h$ cost
$\ll (N+D_*)N^{-h+o(1)}$ by summing $N/\ell+1+N/\varphi(\ell)$ over
the square divisors. The terminal polynomial uses primes below $N^h$
and has bounded coefficients. Thus group coefficients have bounded
multiplicity at fixed $h$, as required in \cite[Lemma 4.1]{L}.
Independent dyadic subdivisions introduce only powers of $L$.

In the subset case use the indicated product of input factors for
$\alpha$ in that lemma and its complement for $\beta$. The lengths
may be partitioned into dyadic intervals for the two products.
Mellin separation of the smooth product weight costs powers of $L$.
Indeed one can truncate the integral at $L^C$ with arbitrarily large
logarithmic savings by smoothness, using divisor moments for the
absolute sums. For example, on the trimmed support the sum of
absolute progression weights at $t$ is $\ll\tau(N-t)^{O(1)}$
and the corresponding sum of absolute mean weights is $L^{O(1)}$.
The input weights before cancellation are $\ll\tau(t)^{O(1)}$.
Cauchy--Schwarz and the ordinary divisor moments therefore bound
the absolute sum by $NL^{O(1)}$ and the contribution of any set of
$V$ exceptional inputs by $\sqrt{NV}L^{O(1)}$. To verify (4.1) of \cite{L}, fix all prime factors of
one rough variable except its largest prime. The allowed values of
that prime form an interval, with the smooth weight handled by partial
summation. Siegel--Walfisz for nonprincipal primitive characters of
conductor $\le L^{C'}$ gives arbitrary logarithmic savings, absorbing
the twists of height $\le L^C$. Summing the reciprocal of the fixed
part costs $O(L)$. The other variables are then summed trivially,
using multiplicativity of the character. A dyadic product restriction
only cuts the interval further. All variables in $\alpha$ are rough
enough for the lemma. The preceding grouping, with $\rho\le\eta$,
proves the claim for these tuples.

The other terms require one long variable of size $\gg X^{2/3}\gg N^{2/3}L^{-2B_I/3}$
or, for $G$, two variables each of size at least $N^{1/2-3\eta}$.
The latter are subdivided smoothly into dyadic intervals.
Put $Z=N^{2/(\log\log N)^3}$, $D=N^{1/100}$. In a long variable $y$
expand the exclusion of primes in $(Z,N^c]$ in decreasing order, stopping
when the extracted product first exceeds $D$. Explicitly the two sums
for $\mathbf{1}_{P^-(y)>N^c}$ are
\begin{equation}
 \sum_{\substack{dk=y,\ d\le D\\ p\mid d\Rightarrow Z<p\le N^c}}
 \mu(d)\mathbf{1}_{P^-(k)>Z}
 \quad+\quad
 \sum_{\substack{dk=y,\ D<d,\ d/P^-(d)\le D\\
                 p\mid d\Rightarrow Z<p\le N^c}}
 \mu(d)\mathbf{1}_{P^-(k)\ge P^-(d)} .
\end{equation}
Here $P^-(1)=\infty$. The second sum follows by resumming the remaining
choices of primes smaller than the last extracted prime. For two
variables expand the second only on the first sum for the first variable.

In any stopped term $D<d\le N^{0.11}$. Use $d$ for $\alpha$, since
$0.11<1/2-x$. To separate $P^-(d)\le P^-(k)$ partition the primes into
intervals of ratio $1+L^{-C}$, and omit the case in which both primes
are in the same interval. Its support consists of integers $t\le N$
divisible by $p p'$ for primes $p,p'>Z$ within that ratio, allowing
$p=p'$. There are
\begin{equation}
 \ll N\sum_{Z<p\le N}\frac1p\big(L^{-C}+1/p\big)
 \ll N(L^{1-C}+1/Z)
\end{equation}
such integers. The total over this exceptional support has arbitrary
logarithmic saving by Cauchy--Schwarz and the ordinary fixed divisor
moments. Indeed the absolute progression sum at $t$ is bounded by
a fixed divisor power of $t$ times one of $N-t$, and the absolute
mean by a divisor power of $t$ times a power of $L$. On the remaining
terms only powers of $L$ many intervals occur. The coefficient of $d$
satisfies (4.1) of \cite{L} by fixing all its prime factors except the
largest. For a fixed squarefree remaining part, the restrictions on the
largest prime, including $d/P^-(d)\le D$, give an interval, with strict
ordering for distinct primes. The case of a single prime is immediate.
Here and in Section~\ref{sec:highswitch} the character estimate is
uniform even after imposing short intervals. Write the chosen input
$n\asymp N_1$ as $up$ with the free prime $p\ge Z$.
After fixing the other factors, the prime lies in an interval
of upper endpoint $\ll N_1/u$. The remaining weight in that variable
has supremum and total variation $\ll L^{C_2}$ for fixed $C_2$,
including the Mellin twists of height at most $L^C$. For any fixed $A,B$
and primitive nonprincipal $\chi$ of conductor at most $L^B$,
Siegel--Walfisz \cite[p.~2]{Vau} at both endpoints and partial summation give
\begin{equation}
 \left|\sum_p W_u(p)\chi(p)\right|
 \ll_{A,B,C_2} (N_1/u)L^{-A}.
\end{equation}
Indeed $\log Z=L^{1-o(1)}$, so any prescribed powers of $L$
can be absorbed by taking sufficiently large fixed logarithmic
savings at the prime scale. No relative estimate in a short interval
is used. The fixed factors cost at most
$\sum_{u\ll N_1}\tau(u)^{C_3}/u\ll L^{O_{C_3}(1)}$,
by the Euler product. All cutoffs here are independent of the modulus. The other coefficient is divisor
bounded. The coupled smooth weight on $dk$ separates by Mellin inversion
as above. This proves the stopped estimates by the same bilinear lemma.

In the terms with $d\le D$, expand $\mathbf{1}_{P^-(k)>Z}$ by the
M\"obius divisors composed of primes $\le Z$, retaining divisors up
to $N^{1/\log\log N}$. The tail of their reciprocal sum is
$\ll\exp(-c_1(\log\log N)^2)$ for some $c_1>0$ by Rankin's argument
as in \cite[Section 4.3]{L}. The same divisor-moment argument just
given bounds the discarded discrepancy to arbitrary logarithmic order.
The extra multiplier per completed variable is now at most
$N^{0.01+o(1)}$. For a single free variable, summing the progression
and the coprime mean with a smooth weight costs $N^{o(1)}$ per modulus
and fixed multiplier. The total is
$\ll N^{1/3+0.01+5/8+\omega+o(1)}$, a power saving for small $\omega$.

For two free variables the cost is $\ll N^{o(1)}\sqrt\ell$ per modulus
and fixed multiplier. A nonunit multiplier contributes zero. For a
unit multiplier apply Poisson summation in both variables. In the
difference between the congruence and the coprime mean the two
frequency axes cancel identically. At nonzero frequencies $u,v$ the
first complete sum is bounded by
$\tau(\ell)\sqrt{\ell\, (u,v,\ell)}$ by the Weil bound \cite[Corollary~11.12]{IK}, and the second
by $(u,\ell)(v,\ell)/\varphi(\ell)$ by the Ramanujan sum formula \cite[Example~4.7(1)]{PM}.
For free lengths $Y_1,Y_2$, the transformed smooth weight is bounded by
\begin{equation}
 \ll L^{O_{A_*}(1)}\frac{Y_1Y_2}{\ell^2}
 (1+|u|Y_1/\ell)^{-3}(1+|v|Y_2/\ell)^{-3}.
\end{equation}
For $d\mid\ell$ the nonzero multiples of $d$ in either decaying factor
sum to $O(\ell/(dY_i))$. Summing over common divisors for the Weil
bound, and over separate divisors for the mean, proves the claimed
cost. The total is $\ll N^{0.02+(3/2)(5/8+\omega)+o(1)}$, again a
power saving. This proves the discrepancy assertion.

\subsection{Use of the approximation in the signed sieve}

In the coprime mean for $H=B_+,G$ one can remove $(t,\ell)=1$ at
cost $O(N^{1-c+o(1)})$ after summing the moduli, since a common prime
factor must exceed $N^c$. The weighted mass of $B_+$ is
$(1+O_{A_*}(\eta)+o(1))I_wN/L$ by Lemmas~\ref{lem:slot}
and~\ref{lem:roughmass}, and that of $G$ is
$O_{A_*}((\eta+L^{-1})I_wN/L)$. For the prime input, primes dividing
$N$ are negligible, and one may omit primes dividing $N$ in the
roughness test and all marks, including for the comparison inputs. All modulus sums then
use $(\ell,N)=1$.

Let $M(t)\ge0$ count the prescribed distinct marks coprime to $N$ dividing $N-t$
and let $J(t)$ be the indicator of the residual roughness condition
with primes dividing $N$ omitted. Let $J^-\le J\le J^+$ be the
pointwise lower and upper polynomials, taking the relaxed upper
cutoff $\min(a,R/2)$ when $R\le3a$. With $P(t)=\mathbf{1}_{\mathbb P}(t)$,
the inequalities used on the support of $w$ are
\begin{equation}
 \begin{aligned}
 M P J &\le M B_+ J^+,\\
 M P J &\ge M B_+ J^- -2M G J^+ - M E .
 \end{aligned}
\end{equation}
Indeed $PJ\ge B_+J-2GJ-E$ before inserting any signed
polynomial. Nonnegativity of $B_+$ and $G$ permits the indicated substitutions. For the lower bound only $R>2a$ is needed. There
$J^+$ at the same level suffices for the correction. The term
with $E$ costs $O(N^{1/2+o(1)})$ by bounded multiplicity of the
marked primes. For even lists with $R\le2a$ one uses zero directly.

The residual polynomials above are the alternating cube sieves of
\cite[Lemma 5.1]{G} with the terminal sieve below $N^h$.
Order eligible residual primes by decreasing interval endpoint,
breaking ties by the prime itself, and denote the precontraction endpoint
at a chosen position by $v_i$. Require
$\sum_{k<i}v_k+3v_i<R$ at odd positions for the upper bound
and at even positions for the lower bound. In inclusion--exclusion
the terms with a given first rejected prefix sum to its signed
divisibility indicator times the exact sifted indicator on subsequent
primes. Thus the omitted terms have the required sign. A passed
cube test implies the square tests at its own position and the next
one since $v_{i+1}\le v_i$. For each fixed multiplicity of a residual
interval, division by its factorial turns the distinct ordered prime
tuples back into the count in this fixed order. For the lower sieve the initial position uses $2a<R$.
All tests use the interval proxies before contraction. Thus the
discrepancy just proved applies term by term to each complete box.
For clarity, the density comparison needed here is one-sided.
Put $R'=\kappa R$, and let $b$ be the actual cutoff, either
$\kappa a$ or the relaxed upper cutoff $\kappa\min(a,R/2)$.
Let $P_h^\pm(R',b)$ be the alternating sum of integrals of
$\prod_i dt_i/t_i$ over decreasing residual sizes in $[h,b)$
passing the respective cube tests, including the empty integral $1$.
At fixed $h$ these are finite. After taking $N\to\infty$ and
refining the residual mesh, the upper and lower comparisons are
\begin{equation}
 \frac{P_h^+(R',b)}{h}\le\frac{F(R'/b)}{b},\qquad
 \frac{P_h^-(R',b)}{h}\ge\frac{f(R'/b)}{b}\quad(R'\ge2b)
\end{equation}
by \cite[Lemma 6.2]{L0}. Indeed, separating the first residual size
$v$ gives $1$ minus the integral of $P_h^\mp(R'-v,v)\,dv/v$
from $h$ to $\min(b,R'/3)$ for the upper sieve and to $b$ for the
lower, with empty integrals set to zero. After division by $h$
these are the linear sieve recursions with starting value $1/h$
between $f(R'/h)/h$ and $F(R'/h)/h$. Induction on
$\lfloor R'/h\rfloor$ gives the stated directions.

At fixed $\eta,\kappa$ choose $\omega$ within the available margins
and then $h$ sufficiently small relative to $\omega$.
The small-prime factors are replaced in each residual term in the
direction dictated by its sign. Their density is
\begin{equation}
 \prod_{\substack{p<N^h\\p\nmid N}}\left(1-\frac1{p-1}\right)
 \bigl(1+O(e^{-c_1m_0\log m_0})\bigr),\qquad
 m_0=\lfloor\omega/(8h)\rfloor,
\end{equation}
by \cite[Section 6, (6.7)]{L0}. The product is asymptotic to
$e^{-\gamma}\mathfrak S(N)/(hL)$ by Mertens' product formula \cite[p.~53, (15)]{Mer}.
The absolute residual integral is at most
$\exp(\int_h^b dt/t)=b/h$, so the normalized terminal error tends
to zero as $h\downarrow0$ after the preceding limits.
Thus, per unit of the mark measure and per input mass $I_wN/L$,
the upper coefficient in units of $I_wH_N$ is at most
$4\bar F(R'/b)/b$ and the lower coefficient at least
$4\bar f(R'/b)/b$ in its active range. For the relaxed upper bound
this gives $4/R'$. The factor $1/\kappa$ disappears in the limit.
At fixed $A_*,a,R$ and $\kappa$ near one the correction involving
$G$ costs $O_{A_*,a,R}(\eta)$ uniformly in $I$ by its mass and the upper comparison.
No uniform bound for absolute sieve coefficients as $\eta\downarrow0$
is needed. Finally send $\eta$ to zero and $\kappa$ to one.
This proves the stated rule.

\subsection{Combining different assignments of the marks}\label{cover}
Let $s$ be the total marked mass and $a'$ the residual cutoff before contraction. For each subset sent to $Q$ let its mass be $q$. Give every remaining mark one digit $0,1,2$, indicating $R_0,U_0,D_0$ respectively. Write $P$ for the digit sum weighted by the mark sizes, and require $P\le 2/7$. Put
\begin{equation}
 L(P)=\min\{1/2+P/2,1-3P/2\},\qquad
 I(q,P)=[q,q+L(P)-s].
\end{equation}
Discard empty intervals. For $\nu$ in this interval, $A,B,B+4C$ from Appendix A.1 are nonnegative. The two capacities $A,\min(B,B+4C)$ sum to $L(P)-s$. Therefore any continuation satisfying the residual squares at total level $L(P)$ fits by using only $Q,R_0$. If $P\le1/4$ and $a'\le1/7$, the same interval also supports level $5/8-3a'/8$. Start the second construction of Appendix A.1 after all the marks, with $C\ge0$ and $z=a'$.

For a proposed common total level $T>s$ take the union of the intervals supporting at least $T$. For fixed $q$ and either kind of continuation it suffices to keep the widest interval. The union need only contain either of the sets
\begin{equation}
 [0,1/3]\quad\text{or}\quad
 [0,l]\cup[h_1,1/2],\qquad l\ge1/8,\quad h_1\le1/3,\quad 2l\ge h_1 .
\end{equation}
In the first case any input with at least three factors has a singleton of size at most $1/3$. For two factors both larger than $1/3$ use the two-variable completion of Appendix A.3. Its cost was independent of the two lengths, and both lengths before expansion are at least $N^{1/3-o(1)}$. In the second case use a singleton of size at most $l$ whenever possible. Otherwise two factors together have size greater than $2l$. For four or more factors take the two smallest. For three take the largest when it is below $1/2$, and the other two otherwise. For two use the smaller if at least $h_1$, leaving a long factor of size greater than $2/3$ in the remaining case. One factor is long in either test.

Products close to one half have already been separated using $G$, and the stopped divisor exponent is at most $.11+o(1)<1/8$. Those terms can always use the first interval. The assignment is fixed for each tuple of dyadic lengths and each complete modulus pattern. No individual progression value is used to choose an assignment. Contraction, discrepancy and the one-sided density bounds apply as before.
\subsection{Truncating Mellin integrals}
The absolute bound used for truncation must cover each full dyadic
box even where the original smooth trim vanishes. The product
variable $t$ in such a box is $O(N)$. At $t\ne N$ use the
divisor moments of $t$ and $|N-t|$ \cite[Lemma~1.3]{PM}. The total absolute cost is
$N(\log N)^{O(1)}$ by Cauchy--Schwarz. At $t=N$ bound the number
of moduli by $N^{.64}$ and use the pointwise divisor bound on the
coefficients. This contributes $N^{.64+o(1)}$. The coprime means
cost at most a fixed power of $\log N$ per input apart from the
input divisor weights. Rapid decay now permits any fixed logarithmic
accuracy uniformly on the dyads. If smooth transitions have relative
width $(\log N)^{-B}$, first fix $B_I$ and $B$ and take the Mellin height
$(\log N)^C$ sufficiently large in terms of $B_I,B$ and the desired
accuracy. All logarithmic losses in the separated bilinear sums
are absorbed by \cite[(83)]{DL}.

\section{Density and arithmetic for the small marks}\label{sec:ldetail}
For $3\le i\le17$ split each interval of length $1/54$ into
$m_n$ equal parts at rank $n$. For the initial comparison the
positive ranks use $(40000,360,60,45,20)$, respectively. For the
stronger comparison we replace ranks two and three as in
Section~\ref{sec:lowgain}. All boxes use right endpoints to test
available levels.
The empty list is evaluated only once. Let $e$ be the descending list of right endpoints before contraction, $s=\sum e_i$. For an ordered list $c$, let $H(c)=\max_i(\sum_{j<i} c_j+2c_i)$ and let $H'(c)$ omit the first test. Empty maxima are zero. For $n=0$ or $e_1\le1/3$, evaluate the following options and take the largest residual. These are the limiting tests, with strict margins provided by contraction or by approaching a level from below.

\begin{enumerate}
\item Use $1/2-s$. For the next option let $p,q,z$ be the first three endpoints padded by $a$. Use $T=3/5$ if $7z<1$ and either $7q<1$ or $3p+q<1$. Otherwise use $24/41$ if $3p+q<1$ or $4q<24/41$, and $39/67$ in the remaining case. Admit $T-s$ if $H(e)<T$.
\item Select a nonempty subset of endpoints of sum $v<1/3$. Let $c$ be the others and $l=\sum c_i$. Use $u-l$ if $u>H(c)$, with $u$ the largest of
\begin{equation}
 \min(1/2,1-4v),\qquad 5/12-v/2,\qquad
 \min((1-v)/2,1-5v/2)\quad\text{(last only for $v<4/15$)}.
\end{equation}
For $v<1/4$, also use $u-l$ with $u=\min(2/5,(1-v)/2,1-5v/2)$ if $c_1<1/5$ and $u>\max(1/3,H'(c))$, taking $c_1=0$ for an empty complement.
\item Use the admissible levels of Section~\ref{level} with strict square tests after the selected prefix and with $7z<1$ for its second level. Also test the interval unions of Section~\ref{cover} at ranks one through three and for the additional rank-four marks below $a$ in the refinement below.
\end{enumerate}
The first two options use the proof of \cite[Lemma 5.1]{G}. The two-group choices in the second option use
\cite[Theorem 1.2 and (4)]{DL}, and the well-factorable choices
use \cite[(5)--(6)]{DL}. When a prime below $a$ is appended,
the ordering and padding are taken with its actual residual cutoff.
For clarity about limiting endpoints, replace the fixed small loss in that proof by a positive quantity tending to zero, increasing $v$ and decreasing $u,T$ before use. The strict tests persist for a sufficiently small loss, since the boxes are finite. After contraction a residual approaching $\kappa R$ from below suffices. The exceptional lower constraint $u>1/3$ persists for $\kappa$ near one. In the code, rounding down $24/41$ and $39/67$ to units of $1/(432m_n)$ is safe. The initial rank-two and rank-three checks use units of $1/(6912m_n)$, including for the extra prime. The replacement calculations of Section~\ref{sec:lowgain} use $1/(6912m_2)$ and $1/(13824m_3)$, respectively, with a further factor of $24$ in the denominator for the continuation test.

\paragraph{Signed density.}
Set $\mathcal F(t)=t\bar F(t)$, $\mathcal f(t)=t\bar f(t)$, extending the former by one to $t<1$ and the latter by zero to $t<1$. The integral equations (cf.\ \cite[pp.~308--309]{Iw} for the classical normalization) are
\begin{equation}
 \mathcal F(t)=1+\int_2^{\max(2,t-1)}\mathcal f(v)\frac{dv}{v},\qquad
 \mathcal f(t)=\int_1^{\max(1,t-1)}\mathcal F(v)\frac{dv}{v}.
\end{equation}
For these options at even $n$ use zero if $R\le2a$, otherwise $4\mathcal f(R/a)/R$. For odd $n$ use $-78$, improved to the larger of $-78$ and $-4\mathcal F(R/a)/R$ when $R>1/20$.
\paragraph{Uniform fallback.}
 Every list used has $s\le30/54$, so the remaining total $y$ of the prime exponents is at least $4/9$ in the limit. Apply \eqref{upp} directly to the complete products, counting all choices of indexed marks. For fixed marked exponents the density of the ordered remaining factors is $J_a(y)=\omega(y/a)/a$ for Buchstab's function $\omega$ (cf.\ \cite[p.~1245, (7)]{Buch}). Indeed $yJ_a(y)=1+\int_a^{y-a}J_a(u)\,du$ for $y\ge a$, with empty integral zero. Multiply the symmetric integral for each rank by the sum of its coordinates and distinguish one coordinate, cancelling its reciprocal and the corresponding factorial. The rank-one term is $1$. On $[2,3]$, $\omega(t)=(1+\log(t-1))/t\le2/3$ by the tangent bound for $\log$ at $3/2$. The delay equation $(t\omega(t))'=\omega(t-1)$ propagates this to $t\ge3$. Thus $K\cdot(2/3)\cdot18<78$ for $K<6.5$ suffices. This use of the upper bound on bad negative boxes is valid before summing the lists, independently of the final subtraction in \eqref{eq:master}.

\subsection{Exposing the least remaining prime}
This step is confined to labels 3 through 17, so its child estimates do not require Section~\ref{sec:highswitch}. Write
\begin{equation}
 V_+(R,t)=4\mathcal F(R/t)/R,\qquad
 V_-(R,t)=4\mathcal f(R/t)/R
\end{equation}
for $R>0$, with $V_-(R,t)=0$ for $R\le2t$, including $R\le0$.
By differentiation of the preceding integral equations,
\begin{equation}\label{identity}
 V_\pm(R,u)-V_\pm(R,v)
 =\int_u^v V_\mp(R-t,t)\frac{dt}{t}\qquad (0<u<v).
\end{equation}
For the minus sign we require $R>2v$. For the plus sign both the derivative and child contribution vanish for $t\ge R/3$.

Apply this step only to ranks two and three with $e_1\le1/3$ and $R>1/19$, and at rank two require also $R>2a$. At rank three $V_+(R,a)<78$. Indeed for $R\le3a$ it is at most $76$, and for larger $R$ use monotonicity of $\bar F$. Thus no fallback credit is combined with the gain.

Count cofactor products sifted to $a/2$, then subtract the products whose least remaining prime has exponent in $[a/2,a)$. Marks already prescribed all lie above this interval. If the parent enters with positive sign use a lower sieve at $a/2$ and upper sieves for the subtractions. For a negative parent the directions reverse. Keeping the old level at every child recovers the original signed estimate by \eqref{identity}. In fact the next position passes its square whenever $2t<R$, so the original placement can be continued with residual $R-t$ and cutoff $t$. For a lower child use zero if $R\le3t$. In a subset option keep the selected subset and append the new prime to its complement. An initially empty complement in the exceptional option has its new first position below $1/5$. In the other options a smaller cutoff preserves all padded size tests.

Split $[a/2,a]$ into 24 equal intervals $[u,v]$. Append $v$ to the original list of endpoints and evaluate the available residual $R_c$ with cutoff $v$. Put $T=R_c+u$. If $T>R$, then $T-t\le R_c$ for $t\in[u,v]$. The allocation at $v$ applies to smaller sizes, so the child may use $T-t$ where positive. For a lower child take zero when $T\le3t$. For each interval take the positive part of the corresponding gain
\begin{equation}
\begin{aligned}
 n=2:\quad &V_-(R,u)-V_-(R,v)-V_-(T,u)+V_-(T,v),\\
 n=3:\quad &V_+(T,u)-V_+(T,v)-V_+(R,u)+V_+(R,v).
\end{aligned}
\end{equation}
If $T\le R$ use zero gain. These are precisely the two differences obtained from \eqref{identity}. Switching on a whole interval is sufficient.

To justify the varying child cutoff, first subdivide into finitely many smaller intervals $[l,h')$. Use $h'$ for the extra mark's endpoint, $l$ for the roughness cutoff and $T-h'$ for the new residual, or $R-h'$ for the old one. For a lower child let $R_*$ be $R$ for the inherited choice or $T$ for a separately certified choice. Include $R_*/3$ among the subdivision points if it is interior. Use the lower sieve for that choice only when $3h'<R_*$, and use zero otherwise. In particular the extra mark in an inherited upper-only assignment stays within its certified cutoff.

Above $R_*/3$ the limiting lower density is zero. In each coarse interval at most one subinterval for this choice loses positive credit at the threshold.

Since $\mathcal f(s)\le s$ for $s\ge1$ by the integral equations, the lost integral is bounded by
\begin{equation*}\tag{B.5a}
 \int_l^{h'} V_-(R_*-t,t)\,\frac{dt}{t}
 \le \int_l^{h'}\frac{4\,dt}{t^2}\le\frac{16(h'-l)}{a^2}.
\end{equation*}
This tends to zero with the mesh, with only finitely many choices before subdivision.

If two distinct primes occur in this small interval, the marked sum can count both. The discrepancy from counting only the least is bounded by a constant times the number of ordered pairs from that interval. Apply
Lemma~\ref{lem:collisions} before inserting either child polynomial.
The old marks exceed $N^{\kappa l}$ and the exact remaining
cofactor is free of primes below $N^{\kappa l}$. For $p\nmid N$
the omitted primes dividing $N$ cannot divide $N-p$. Thus both
conditions used in the sieve of that lemma hold. This estimate
is required for the lower child of a negative parent, where
overcounting would otherwise invalidate the lower bound.
Squares cost $o(\delta_I H_N)$ since the new primes are above
$N^{\kappa/36}$. The new position is separate from the original
labels and changes none of their factorial divisors.

All assertions here use contracted sizes first. Multiplication of both arguments of $V_\pm$ by $\kappa$ gives the common factor $1/\kappa$. Send the auxiliary mesh to zero before removing contraction. This establishes the gain without an assumption on prime counts at a moving endpoint.

\subsection{Directed evaluation of the signed sum}
Write $Y_0$ for either numerator $\mathcal F,\mathcal f$ and $W_0$ for the other. In the active region $Y_0'(s)=W_0(s-1)/(s-1)$. Induction on unit intervals gives $0\le Y_0(s)\le s$ for $s\ge1$ and $0\le Y_0'\le1$ off the knots. Differentiation gives
\begin{equation}
 |Y_0''(s)|\le2,\qquad
 \left|\left(\frac{W_0(v)}{v}\right)''\right|
 \le \frac2v+\frac2{v^2}+\frac{2W_0(v)}{v^3}\le6\qquad(v\ge1).
\end{equation}
Take one-sided derivatives within a smooth interval. The mesh $1/M$ contains all knots. The errors on one step of trapezoidal integration and linear interpolation are bounded by $1/(2M^3)$ and $1/(4M^2)$, respectively. The trapezoidal increment starting at $j/M$ of the integrated variable is
\begin{equation}
 \frac{(j+1)W_0(j/M)+jW_0((j+1)/M)}{2j(j+1)}.
\end{equation}
The coefficients are nonnegative. Outward rounding with the indicated errors therefore encloses the true solution by induction.

\paragraph{Integration over the marked intervals.}
Include the empty list in this class. For the 527 lists, \texttt{low.cpp} uses $M=25000$ and integer scale $10^{16}$. For a mark subinterval with endpoints $i/(54m_n)$ and $(i+1)/(54m_n)$ enclose $m_n\int dt/t$ by
\begin{equation}
 \frac{2m_n}{2i+1}\le m_n\log\frac{i+1}i
 \le \frac{m_n(2i+1)}{2i(i+1)}
\end{equation}
by convexity. Use lower products for positive credits and upper ones for costs, dividing by $m_n^n$ after summation. The program sorts the subbox indices within each identical label. If $n_{ij}$ marks in label $i$ have subbox $j$, cancelling the number of permutations against the label factorial leaves the divisor $\prod_{i,j}n_{ij}!$. The directed calculations use signed 128-bit intermediate products. 
\paragraph{A smaller uniform charge.}
In the uniform fallback above, put $w_*=71/125$.
On $2\le t\le3$ the tangent for $\log(t-1)$ at $t-1=1/w_*$
gives
\begin{equation}
 1+\log(t-1)\le w_*t+\log(1/w_*)-w_*<w_*t .
\end{equation}
The last inequality follows from $w_*\sum_{j=0}^4w_*^j/j!>1$.
The delay equation for $t\omega(t)$ propagates $\omega(t)\le w_*$
to every $t\ge2$. All endpoint totals are at most $240/432$.
The remaining total is at least $4/9$ in the limit, so the argument
of $\omega$ is at least eight. Consequently
$18K_0w_*<66$ and $-66$ is an available lower bound for each odd
signed density under either upper coefficient.

\paragraph{Initial contributions by rank.}

For the initial comparison take the empty list and rank one
from \texttt{prior/low.txt}, and the finer rank-two term
from \texttt{prior/finer.txt}, with the least-prime gain above.
For rank three use $60$
subintervals per band and the same $24$ least-prime intervals as
in Appendix B.1. Evaluate the original parent with its
least-prime credit when eligible. Compare the resulting signed
bound with $-66$ only \emph{after} the credit. This avoids adding
a sieve gain to a complete-product bound. On a box with total level
already $5/8$ no extra credit is needed.

For ranks four and five use $45$ and $20$ equal subintervals per
band. Allow the interval test of Appendix A.5 also at these two
ranks. Its proof treats any finite set of marked positions. More
explicitly, enumerate the $2^n$ subsets for the first modulus group.
For each complementary assignment with digit sum $P\le2/7$, use
the interval $[q,q+L(P)-s]$ of that section, where $s$ is the
total and $q$ the selected mass. For $P\le1/4$ the interval also
supports the second continuation. Merge the eligible intervals
at each trial level and require one of the two covering conditions
there. A skipped trial forfeits only a possible improvement.
Use the new fallback at rank five. No extra least-prime credit is
used at ranks four or five.

The six initial lower contributions in rank order, in units of $10^{-14}$,
are
\begin{equation}
\begin{aligned}
 &2021254133677012,\quad -2479486831390703,\quad 1215700500741562,\\
 &-312250879996190,\quad 34405453561392,\quad -2837460926112 .
\end{aligned}
\end{equation}
They sum to $4.76784915666961$. The changed ranks replace the
corresponding old contributions.

\paragraph{Directed integer arithmetic for the low ranks.}
We bound the integer ranges for the initial and replacement terms.
Write $M=25000$ and $P_0=10^{16}$. The per-step allowance is
$320/P_0$ on each side. If $E$ bounds the largest endpoint error
so far, the next error at step $j$ is at most
\begin{equation}
  (1+1/j)E+641/P_0 ,
\end{equation}
since the sum of the two trapezoid coefficients is
$(2j+1)/(2j(j+1))\le1/j$. The product of these factors from
$j=M$ to $24M-1$ is $24$. Including directed interpolation, the
numerator error is therefore at most
\begin{equation}
  24\cdot23M\cdot641/P_0 + 1/(2M^2)+1/P_0 <10^{-6}.
\end{equation}
For active calls the residual denominator before scaling is at
least $1/20$, so the density error is below $10^{-4}$. At every
cutoff used here $b\ge1/36$. The true density is at most
$\max(4/b,4/R)\le144$, by the elementary bounds for the two
numerators in Appendix B.2. Each accumulated sum of positive
interval gains is at most $\int_{a/2}^a4\,dt/t^2=72$.
Indeed each gain is bounded by the larger of two nonnegative
child integrals, and an active lower child has numerator at most
its argument. For the upper child of a pair, $T_i-t>t$.
The accumulated upper sum of child costs in the adaptive comparison
is below $72+48\cdot10^{-4}<73$.

These bounds also check the integer ranges. Before division by
the fixed scale, density values and the intermediate sums and
differences fit in signed 64-bit integers, since even $600P_0<2^{63}$.
The marked mass scaled by $m_n^n$ is at most one, including
the directed enclosure, as each one-step factor is below $1/2$.
There are at most $45^4$ subboxes per list in these computations.
The products of two scaled quantities are below $10^{35}$, and
even the unaveraged sum after multiplication by the integer
amplitude is below $45^4\cdot 300P_0\cdot10^9<10^{35}$.
They fit in signed 128-bit integers. The divisor $P_0$ times
a subbox symmetry is at most $120P_0$, and the final divisor
is at most $45^4\cdot10^{11}$. Each rounded list contribution
has absolute value below $146\cdot10^{14}$ since the signed
density is either a negative cost improved by at most $72$, or a
positive parent bound at cutoff $a$ improved by at most $72$.
Thus even the sum of the absolute values for all $527$ lists
fits in a signed 64-bit integer.

The largest marked denominator before the factor $24$ in the two
replacement ranks is $54\cdot600\cdot128=4\,147\,200$.
The finer denominator $D$ is at most $99\,532\,800$.
All endpoint masses are multiples of $24$ in these latter units,
and $D$ is divisible by $24$. Therefore the divisions by $2,3$
in the new interval endpoints are exact, as are the cutoff
divisions by $2$ or $3$. In the notation of the continuation,
$h=w+\delta-C=q+5/8-s-C$ for $C>\delta$.
The last two intervals have endpoints
\begin{equation}
  [\max(q,h-4\delta/3),h],\qquad
  [\max(q,h-C-5\delta/3),h-C+\delta].
\end{equation}
For $\delta>0$ the largest index with
$(1+4j/3)\delta<C$ in these units equals
$\lfloor(3(C-\delta)-1)/(4\delta)\rfloor$.
Only its right endpoint needs testing. The product $3(j+1)z$
is formed in signed 64-bit arithmetic. All other operations in
the new integer test are within $10D$ in absolute value.
In particular a recursion tests $P$ before continuing, so
$7P$ is at most $2D+14D/3$ when a newly assigned digit is
first tested. There are at most $4^n$ assignments and three
intervals per assignment, matching the allocated storage.

\section{Two integer calculations of the angular mass}
Write $t_k=1-\sum_{j<k}t_j$. Label a coordinate by its uncontracted band index in Section~\ref{intro}, using a dummy unmarked label otherwise. On each cell let $W$ be the sum of the signed weights over subsets of the positions as in Section~1. Repeated labels retain all their multiplicities. We need
\begin{equation}
 U=\sum_{k=3}^{17}\int_{1/18<t_1<\cdots<t_k}
 \frac{\max\{W,0\}}{t_1\cdots t_k}\,dt_1\cdots dt_{k-1}.
\end{equation}
The integral is taken on the ordered simplex. Rank 18 contributes no volume. The boundary of every band has measure zero.

\subsection{A geometric expansion on the split grid}\label{app:geometric}

In units of $1/432$ use left endpoints divisible by eight from
$24$ upwards, with width eight. Split $[144,192)$ into unit
intervals. Units $144$ through $184$ carry their respective high
labels. For a low interval starting at $i$ the label is $i/8$.
Enumerate the nondecreasing lists satisfying
\begin{equation}
 0<r=432-\sum_j i_j<\sum_j w_{i_j}.
\end{equation}
Write $t_j=(i_j+z_j)/432$. If the multiplicities are $n_i$, the contribution is
\begin{equation}
 \frac{432\max(W,0)}{\prod_i n_i!}
 \int_{\substack{\sum z_j=r\\0\le z_j\le w_{i_j}}}
       \prod_j\frac{1}{i_j+z_j}\,dz_1\cdots dz_{k-1}.
\end{equation}
Eliminating one coordinate gives the factor 432, and symmetry accounts for the factorials.

For $d=7$, $m_i=2i+w_i$, define
\begin{equation}
 R_i(z)=2\sum_{h=0}^d m_i^{d-h}(w_i-2z)^h.
\end{equation}
Then $(i+z)R_i(z)=m_i^{d+1}-(w_i-2z)^{d+1}$. Division of $R_i$ by $m_i^{d+1}$ and by $m_i^{d+1}-w_i^{d+1}$ gives lower and upper bounds for the reciprocal. All bounding polynomials are positive on their intervals.

The slice integral is a convolution at $r$. Express each restricted polynomial as the difference of its two rays starting at $0$ and $w_i$. For a ray starting at $b$ use coefficients $R_i^{(j)}(b)$ in the basis $(z-b)^j/j!$. In a product of $k$ such coefficient polynomials, a term of degree $j$ and total shift $s$ contributes the signed coefficient times
\begin{equation}
 \frac{(r-s)_+^{j+k-1}}{(j+k-1)!}.
\end{equation}
This follows by integrating monomials on the simplex. Reflection of all coordinates replaces $r$ by $\sum_j w_{i_j}-r$ and shortens the sum. 
Rounding each cell outwards at scale $10^{24}$ gives the first
upper endpoint in Section~\ref{sec:numbers}.
\subsection{An independent upper sum on the angular cells}

For each $3\le k\le17$ and $1\le r<k$, enumerate partitions of
$54-r$ into $k$ parts at least three. Split each of the $e$
coordinates of index $18$ through $23$ into eighths of offset
$b_j\in\{0,\ldots,7\}$, nondecreasing at ties. Keep only cells
with $0<8r-\sum b_j<8(k-e)+e$. At least one ordinary factor
remains, since three coordinates of size at least $1/3$ have
no positive slice.

Let $B_i=i(i+1)$, $z=u(1-u)$, and put
\begin{equation}
 P_i(u)=(i+1-u)(B_i^2-B_i z+z^2),\qquad 0\le u\le1 .
\end{equation}
The identity $(i+u)P_i(u)=B_i^3+z^3$ yields a degree-five upper polynomial $P_i/B_i^3$ for the reciprocal, and division by $1+(4B_i)^{-3}$ gives a lower polynomial. These differ from the degree-seven bounds in Appendix~\ref{app:geometric}.

Convolve the $P_i$ restricted to $[0,1]$, working in the local coordinate $s\in[0,1]$ on each unit interval. If $Q_m$ is the old polynomial at $m+s$, set out-of-support pieces to zero. The new piece is exactly
\begin{equation}
 \int_0^s P_i(v)Q_m(s-v)\,dv+
 \int_s^1 P_i(v)Q_{m-1}(1+s-v)\,dv .
\end{equation}
The second term is the first operation with both polynomials reflected and argument $1-s$. For a polynomial of degree at most $d$ store the integers $(d-j)!\,Q^{(j)}(0)$. Reflection uses entries $(-1)^j\binom{d-j}{k-j}$ for $k\ge j$. Convolution of monomials contributes $i!j!s^{i+j+1}/(i+j+1)!$ for degrees $i,j$. After a further degree-five factor the new degree bound is $d+6$ and the factorial ratio $(d+5-j-i)!/(d-j)!$ is integral. This verifies the integer recursion starting with degree five.

For $e=0$ evaluate at $r$. Otherwise convolve the $k-e$ ordinary
factors first. For each resulting polynomial $Q$ on a unit interval
and $d=6(k-e)-1$ form $8^dQ((b+u)/8)$ by the binomial formula
for $0\le b<8$. For each split factor of coarse index $i$,
$dx/(i+x)=du/(8i+b_j+u)$ on its chosen eighth. Convolve the
rescaled pieces with these new factors, evaluate at $8r-\sum b_j$
and divide by $8^d$. There is no additional Jacobian, since an
ordinary factor was eliminated. Apply the common factor
$54\max(W,0)/\prod n_i!$ with multiplicities after splitting.
Rounding outwards at scale $10^{22}$ gives the second enclosure.
\section{Finite integrations for the complete-product estimate}\label{sec:udetail}
The switch indices and auxiliary functions here refer to \cite{L}.
The source files in this appendix are in \texttt{verification/prior/base}.
\subsection{The first four levels}
Use $\rho=.19998$, $T_*=100000/161871$ and $e=1/480000$ from \cite{L}. In this section $H_r$ with a small integer subscript denotes a switch integral in \cite[Lemma 8.1]{L}. It is distinct from the representation unit $H_N$. For the fixed upper sieve in \cite[Section 7.1]{L}, Lemmas 8.1 and 12.1 there give
\begin{equation}\label{cost}
 K_{\rm act}\le K[T_*]+J(T_*)+I_4-H_3-H_4-H_5-H_6,
 \qquad H_r\ge0 .
\end{equation}
This keeps all switches of the original rule. Discarding a nonnegative saving merely weakens the estimate. The lower third choice is already included.

We start from the defining formulas. Put $b_*=T_*/\rho-3$. Multiplying the first 25 terms of the series for $\log(1+x)$ and $(2+x)^{-1}$ gives a positive upper bound on $(0,b_*]$ by the alternating-series test. Rational integration gives
\begin{equation}
 K[T_*]=\frac4{T_*}\left(1+\int_0^{b_*}\frac{\log(1+x)}{2+x}\,dx\right)
 <6.486990901349708732 .
\end{equation}

\paragraph{First failures at three.}
The program in \texttt{audit11} partitions the ordered simplex by the affine tests in \cite[Sections 7 and 11]{L}. Start with $R=x+y+3z<c$ and $R\ge(1+x)/2-e$. Remove every possible retention region in turn by half-space cuts. Triangulate each remainder, verifying volume conservation over the rationals. For $r=c-x-y-z$ the integrand on the resulting cells is
\begin{equation}
 4\log((r-z)/z)/(xyzr).
\end{equation}
On each of the five affine variables $u=x,y,z,r,r-z$ take the midpoint $M_u$ of its range. Bisect until $\max|1-u/M_u|=a_0<1/5$. Expand the four reciprocals and the logarithm in these deviations. The absolute degree-$j$ contribution after normalizing the reciprocals is bounded by $3\binom{j+4}{4}a_0^j$. Bound the tail by the first omitted majorant divided by $1-a_0(n+6)/(n+2)$ at degree $n$. Integrate using the equal means of Bernstein basis functions of a given degree. The program uses directed intervals in units of $2^{-88}$. With 103 tetrahedra for the first evaluation and two different partitions for the second, it gives
\begin{equation}
\begin{aligned}
 .00662993521873368965171834 &<J(T_*)<.00662993521873368965171849,\\
 .01249185055373726156885244 &<J(5/8)<.01249185055373726156885268 .
\end{aligned}
\end{equation}

\paragraph{The fourth error integral.}
The program \texttt{audit4/four.cpp} implements the box and level comparison of \cite[Section 12]{L}. Use four ordered left indices $i,j,k,r$ of a mesh $1/m$, with $r/m\ge .006$. Compute the lower ordinary level, including the possible lower third choice. Reject boxes with a uniformly valid high choice. Split the remaining level range into four parts. For each one merge the fifth-prime intervals on which the integrand is zero. All removals round inwards. For upper and lower sums $S^+,S^-$ of the four sizes, fourth upper endpoint $W$, and level interval $[\lambda_0,\lambda_1]$, set
\begin{equation}
 \alpha=\lambda_0-S^+,\quad \beta=\lambda_1-S^+,\quad \xi=\lambda_1-S^-,
 \quad P(s)=s\big(\bar F(s)-\bar f(s-1)\big).
\end{equation}
Use $P(s)=1$ through three, $P(\infty)=0$. The upper charge, for merged intervals $(a,b)$ and index multiplicity factorial product $\Pi$, is
\begin{equation}
 \frac{4(\lambda_1-\lambda_0)}{\alpha\beta\,ijkr\,\Pi}
 \left(P(\alpha/W)-\sum_{(a,b)}[P(\xi/b)-P(\alpha/a)]_+\right).
\end{equation}
Monotone endpoint sums for the linear sieve functions on the mesh $1/65536$ give outward bounds for $P$ at scale $10^8$. The level grid has denominator $10^4m$. Round each charge up at scale $10^{18}$. At $m=3500$ we obtain $529407151$ boxes and $5978431436093254$ units. Including five more units for $w<.006$ by \cite[Lemma 12.2]{L} gives
\begin{equation}
 I_4\le .005978431436093259 .
\end{equation}
This gives the rounded fourth charge used in Section~\ref{sec:up-audit}.

\paragraph{Third and fourth switches.}
The calculation in \texttt{audit34} splits by the winning affine branches, using exact rational vertices and determinant volumes. The third integral uses a polynomial enclosure of the delay function on each successive interval, with outward bounds on the discarded tail. For the fourth integral use positive simplex lower bounds at delays $[1,3],[3,5],[5,7]$. Integrate the gap of the two levels against a reciprocal product by weighted convexity or a cubic lower estimate, keeping the larger. The rational majorants, recursions and integer scales are given alongside the programs. The calculations give
\begin{equation}
\begin{aligned}
 .020093104976440632095140870&\le H_3\le .020093104976441497982834435,\\
 .013043102691026544&\le H_4 .
\end{aligned}
\end{equation}
The fourth sum uses $8169011$ simplices. These satisfy the one-sided requirements in \cite[Propositions 9.4 and 10.4]{L}.
Drop $H_5$ and $H_6$ from \eqref{cost}. With outward rounding this gives
\begin{equation}\label{coarse}
 \begin{aligned}
 K_{\rm act}&<6.486990902+.006629936+.005978432
                  -.020093104-.013043102\\
             &=6.466463064<6.46647.
 \end{aligned}
\end{equation}
\subsection{The fifth and sixth switches}

For the truncated rules $A_r$ of \cite[Lemma 8.1]{L}, the decreases
are $K(A_{r-1})-K(A_r)=H_r$. A prefix may occur at both ranks.
The sixth comparison starts from the level after every earlier switch,
including the fifth. This telescoping is essential in \eqref{cost}.

\paragraph{Fifth switch.}
The separate calculation in \texttt{audit5} bounds $H_5$ of
\cite[Section~8]{L} by direct subdivision in the five ordered sizes
$x,y,z,t,s$. Write $S=x+y+z+t+s$, $R=x+y+3z$.
For a delay range $[a,b]\subset[2,6]$, start with the ordered simplex
of largest coordinate $\le.19998$ and impose
$R<5/8$, $S+as<5/8$, $S+bs>T_*$. Test every third high choice
retaining $R$. In the absence of such a choice test the ordinary
and lower retention rules of \cite[Section~7]{L}. This suffices
since all those other levels are below $T_*$.
Use as reference the winning third high level, or $T_*$ on a
retained triple with no high choice. Increase the reference to
the best passing fourth high level if larger. Finally test all fifth
choices above both the reference and $S+as$.

The first two full squares are below $T_*$. The next two are
at most $R$ and the fifth is below $S+as$. All the complementary
tests are imposed on the proposed levels, apart from the final
one at depth three which is automatic from $R$. A high choice
requires its digit sum to lie in $(.235,.255)$, so candidates
with total digit multiplicity one are irrelevant. Each comparison
with the minimum of two affine expressions requires both
inequalities. Cut by them and the guard planes in succession,
keeping the previous level on all rejected pieces and splitting
the accepted part where the two expressions coincide.

Let $U$ be the reference minus $S$ raised to at least $as$, and
$V$ the winning fifth level minus $S$ lowered to at most $bs$.
Split at these two tests so both are affine. For $V>U$ use
$D(q)=q^2\bar f'(q)$, which is convex on $[2,6]$.
Indeed $D'(q)=q\bar F'(q-1)$ and
$v\bar F''(v)\ge-2\bar F'(v)$ on the two smooth ranges,
with matching first derivatives at the join.
For any tangent minorant $D(q)\ge A-Bq$, $B>0$, averaging over
$u\in[U,V]$ gives a lower bound for the integrand
\begin{equation}
 \frac{4(V-U)\bigl(As-B(U+V)/2\bigr)}{xyzts^2UV}.
\end{equation}
Here the average of $u^{-2}$ is $1/(UV)$ and its covariance with
$u$ is nonpositive. Choose the tangent on each simplex so that the
bracket is nonnegative at all vertices.

For the table in \texttt{planes.py} the midpoint and trapezoid
directions on $[2,4]$ also follow from
\begin{equation}
 q^3\bar f''(q)=-q^2/(q-1)^2-2q/(q-1)+2\log(q-1)<0
\end{equation}
on the interior, with one-sided limits.

The program \texttt{switch\_check.py} independently checks all 129
affine minorants. It uses the explicit
logarithm below four. Above four it integrates the products of
degree-17 Taylor expansions of $\log(1+x)$, $1/(2+x)$ and $1/(3+x)$
on successive intervals of width $1/32$, with $x=q-4$.
Each local remainder is bounded by $10^{-26}$, since
$32^{-18}<10^{-26}$. The integrated functions are
$\bar f(2+x)$ and $\bar F(3+x)$, using
$(3+x)\bar F(3+x)=1+\int_0^x\bar f(2+t)\,dt$.
Then $D(q)=q\bar F(q-1)-\log 3-\int_0^x\bar F(3+t)\,dt$.
The error allowance $10^{-23}$ for the intercept and slope magnitude
covers the products, integration over length two and rounding at
$10^{-40}$, as detailed in the checker. The stored intercept is
no larger and the stored slope magnitude no smaller than the exact ones.

For barycentric interpolation on the resulting five-simplices
round both numerator factors $d,h$ down at vertices and the
eight denominator factors up at vertices in units of $10^{-9}$.
Write $D_0=\sum_i d_i$, $H_0=\sum_i h_i$, $P=\sum_i d_i h_i$ and
$W=D_0H_0+P$. The mean of $dh$ is $W/42$. Under the probability
proportional to $dh$, the mean barycentric coordinates are
\begin{equation}
 \frac{(D_0+d_i)(H_0+h_i)+P+d_i h_i}{8W}.
\end{equation}
These follow from the ordinary simplex moments. Evaluate the convex
reciprocal product at these means for a lower bound. For the subdivision, after each affine cut keep the supporting
planes of the vertices and add the cutting plane. Two vertices form
an edge if no third vertex belongs to every common supporting plane.
This follows by taking their minimal common face. Cone the facets
opposite a chosen vertex to it, recursively on each facet. Interiors
are disjoint and the simplex volume is the absolute determinant of
the six homogeneous rows divided by $120$ and the product of the
six denominators. Round each
integral down to units of $10^{-18}$. Omitting any polytope of at
least 128 vertices can only decrease the result.
On $[2,4]$ the $26183097$ priced simplices alone give
$H_5\ge .009258805499466547$.
The disjoint delay interval $[4,6]$ contributes at least
$.000606504739934099$ on $88487628$ priced simplices, giving the
stronger combined lower bound $H_5\ge .009865310239400646$.
\paragraph{A direct lower bound for $H_6$.}
Write $c(p)=\min\{(1+p)/2,1-3p/2\}-1/480000$.
Here section and lemma numbers for the numerical procedure refer to \cite{L}. The first five sizes are partitioned at mesh $1/1000$, the sixth at
$1/2000$, restricting its upper endpoint to the lower endpoint of the
fifth size or less. Keep boxes on which the rank-three choices of
\S7.1 certify both odd cubes. The optional low choice is used only
when the fifth cube is already below the third throughout the box.
Each intervening high switch can only increase the level.

Use the eight disjoint level intervals with endpoints
$\alpha_j=.617800+.000900j$, $0\le j\le 8$, all above $T_*$.
Put
\begin{equation}
 h_j(p)=(c(p)-\alpha_j)_+-(c(p)-\alpha_{j+1})_+ .
\end{equation}
For a previous high switch pad the digits through five with zeros.
Keep every such potential competitor whose complementary squares
can be below $5/8$. The padded positions satisfy the full squares by
the two retained odd cubes. For a new assignment require last digit
one or two and all complementary squares at most $.617775$ throughout
the box. Write $p_a$ for its weighted sum. In the $j$th interval the
mean length available to the new switch is at least
\begin{equation}
  \left[\max_{a\,\mathrm{new}}\mathbb E h_j(p_a)
      -\sum_{b\,\mathrm{previous}}\mathbb E h_j(p_b)\right]_+ .
\end{equation}
For the justification, take the pointwise maximum $M$ of the
certified new lengths (zero for an empty set) and the sum $B$ of
all charged earlier lengths. On the ordered box the gain dominates
$[M-B]_+$. Permute the digits together with the sizes within each
equal-index group. The largest complementary square among its
zero digits occurs at its last zero when evaluated at the common
upper endpoints. It depends only on the counts in the group.
The old filter allows six mesh widths for the possible drop of a
complementary square, since there are at most five positions and one
doubled size. Thus $M,B$ are symmetric, although a single placement
need not be. Integrate this symmetric minorant on the unordered box,
dividing the volume by the product of multiplicity factorials.
Only now use
\begin{equation}
 \mathbb E\bigl([M-B]_+\bigr)\ge [\mathbb E M-\mathbb E B]_+
 \ge\left[\max_a\mathbb E h_j(p_a)-\sum_b\mathbb E h_j(p_b)\right]_+.
\end{equation}

For independent uniforms with weighted sum $p$ of upper endpoint $P$
and nonzero widths $w_1,\ldots,w_n$, successive integration gives
\begin{equation}
 \mathbb E(p-s)_+=
 \frac{\sum_{J\subseteq\{1,\ldots,n\}}(-1)^{|J|}
             (P-s-\sum_{i\in J}w_i)_+^{n+1}}
      {(n+1)!\prod_i w_i}.
\end{equation}
This evaluates $h_j$ exactly by piecewise linearity. The table in
\texttt{tents.py} rounds at scale $2000\cdot10^7$, upwards on the
old and downwards on the new terms. For the level density, put
$S=\sum t_i$ and $D_0(s)=-s^2\bar F'(s)$. Use the lower bound on
$D_0((5/8-S_{\min})/t_{6,\min})$ at the next point of the mesh
$1/32768$ as in \cite[Lemma 12.8]{L}, discarding arguments above ten.
Bound $(5/8-S)^2\prod_i t_i$ above by endpoint tests using the
sign of $1/t_i-2/(5/8-S)$, separating factors when the sign is
undetermined. Multiplying the lower mean length by the lower density
and the ordered volume gives a lower sum for Lemma~8.1.
The calculation in \texttt{h6.cpp} gives
$10^{18}H_6\ge 2191181235303517$.

The lower bound uses $562629828$ prefix boxes. It suffices for the
second comparison in Section~\ref{sec:up-audit}. We do not use the
larger value $.003083439581439755$ in \cite[Lemma 32.1]{L} or
claim to verify that value here.
The independent check in \texttt{switch\_check.py} integrates over
the level $\lambda$, using the probability that
$2(\lambda+1/480000)-1<p<2(1-\lambda-1/480000)/3$ up to the peak.
The antiderivative of the distribution function at $u$ is
$\mathbb E(u-p)_+$. Repeated integration over uniform variables checks
all $61\,488$ rounded mean lengths.

All summands in both switch computations are nonnegative. From
\cite[Theorem 7.3, Lemmas 8.1 and 12.1]{L} and the bounds of Appendix D.1,
$H_5+H_6\le K(A_2)\le K[T_*]+J(T_*)+I_4<6.5$.
This bounds all partial sums, including parallel reductions in
units of $10^{-18}$, by $6.5\cdot10^{18}<2^{63}$.

\subsection{Changing the rule on disjoint intervals}
Here $H=5/8$ and all references to numbered tests and lemmas in this subsection refer to \cite{L}. We work with the literal recurrence. The fixed rule is admissible by Proposition~17.5 and Lemma~6.5, and its limiting coefficient is $K_{\rm act}$ by Theorem~7.3. We use (6.1) alone in every new partition test. Thus the comparison applies in either partition class of \S6.1. By \S18 an omitted odd term has value zero and removes all its descendants. An increase $V$ in a first or third odd value in units of $2e^\gamma$ decreases the root coefficient by $4V$ per unit of the logarithmic volume of its prefix. This uses the odd number of minus signs in the recurrence and the factor $2e^{-\gamma}$ at the root.

\paragraph{A single decision on each previously omitted triple.}
For $x\le\rho=.19998$ take upper corners $(X,Y,Z)=(i,j,k)/m$ with $m=8000$, $i>j>k$, $X\le\rho$, $S=X+Y+Z$ and $S+2Z<H$.
Test omission against the full fixed rule of \S7.1, including the additional low choice and all high choices. As in \S27.3 use lower corners for the cube and squares and upper bounds for candidate levels, dropping $e$. Reject a box if any retention remains possible. In particular
\begin{equation}
 X+Y+3Z>(1+X)/2,\qquad
 Y+2Z\ge 3(Y+3Z)/4>3(1-X)/8>2/7.
\end{equation}
All first terms here are retained and the second terms are compulsory. Hence on these boxes the old third value is exactly zero.

Take the singleton assignment of \S27.3 for fourth sizes $0<t\le Z/32$. On each remaining interval $[a,b]$ of length $Z/J$, $J=384$, let $s=S+b$. For each selected subset of the four positions let $q$ be its upper sum. On the complement maximize
\begin{equation}
 c=\min\{(1+p_a)/2,1-3p_b/2\}
\end{equation}
over digits $0,1,2$ with $p_b\le2/7$, where $p_t$ is the digit sum at fourth size $t$. Keep $q<1/2$ and $c>\max(s,1/2)$. Starting with Lemma~28.2 or $1/2$, make up to ten bisections towards $H$ in integer units $1/M$, $M=24mJ$. For a trial level $d>s$ above $1/2$ set
\begin{equation}
 D=\max\{d,2(\lfloor 5M/18\rfloor+1)/M\},\qquad
 G=(0,1/2)\setminus\bigcup_{c\ge d}[q,q+c-s].
\end{equation}
Apply Proposition~26.4 at total $D$, with $G_1=G\cap(1-3D/2,1/2)$ and $G_2=G\cap(0,1/3]$. Require
\begin{equation}
 1\notin G_1+G_1+G_1,\qquad
 1/2\notin G_1+G_1,\qquad
 ((G_1+G_1)\cup(G_2+G_2))\cap G\cap(1-D,1/2)=\varnothing.
\end{equation}
The last target is open, so the endpoint $1/3$ in $G_2$ may be omitted. In that test the target gap cannot precede either summand gap, since both summands are positive. These observations justify the ordered gap loops. A trial at or below $s$ can be replaced by $s+2/M$ and tested afresh. Only a successful test can raise the level, by Lemma~29.3. At $d=1/2$ the total restriction alone suffices. In each bisection a midpoint is rounded down to an even number of units. If the current upper bound is within two units of the lower one, stop. Discard the entire box if any chosen level $d(t)$ fails $d(t)>S+b$ on these intervals.

\paragraph{The pointwise test before averaging.}
Write $R=m(H-S)$, $g=\min(R-2k,2k)$, $r=2k+g$. Compute a lower bound $v$ for the corner value in Lemma~27.2. Start with
\begin{equation}
 \frac{2mg(3r^2+g^2)}{3r^4},
\end{equation}
round down at scale $10^{12}$ and subtract one unit for the smallest fourth interval. On every other fourth interval subtract, for each of six successive level parts $[L,U]$ of $[d(t),H]$,
\begin{equation}
 \frac{D_0((L-S-b)/b)(U-L)(b-a)}{2}
 \sum_{\tau\in\{a,b\}}\frac{1}{\tau(L-S-\tau)(U-S-\tau)} .
\end{equation}
The leading term follows from $\bar f(R/k)\ge\bar f(r/k)$ and the first two terms in the positive series for $2\operatorname{arctanh}(g/r)$ as in Proposition~28.8. The subtractions use Lemma~28.3. The internal level endpoints round down to units $1/M$. Each endpoint charge rounds up at scale $10^{12}$. For $D_0(u)=-u^2\bar F'(u)$ use one through three, the upper bound of Lemma~12.8 at the preceding mesh point of step $1/32768$ through ten, and the upper bound at ten thereafter. If $H-S\le4b$ the six bounds have the same derivative factor and can be combined before rounding.

Let $\Delta_i$ denote the decreases from $X_i$ in $(X_1,X_2,X_3)=(X,Y,Z)$ to $(x,y,z)$, and put
\begin{equation}
 C=\max\left\{\sum_i\Delta_i-\frac1m,\
      \frac{\max_i\Delta_i+\max_{X_i\le1/7}\Delta_i}{2}\right\},
 \qquad \epsilon=\sum_i\Delta_i-C.
\end{equation}
The inequality $Y+2Z>2/7$ permits at most two copies of the first three sizes in any allowed digit sum. Of two copies one must have size at most $1/7$. The maximum in $C$ is defined since $Z<1/8$. This justifies both the shortened search for $c$ and the bound $2C$ for the decrease of a digit sum. If that decrease is $2b'$, the complement loses at least $b'$ and the selected sum cannot increase. Hence the old assignment works with $c-b'\ge d(t)-C$. Each completion condition satisfied at $D$ still holds at a smaller total. If $d(t)-C\le1/2$, the total restriction suffices. This is the transfer in Proposition~28.8 and Lemma~28.7, applied interval by interval. We use the fourth level $d(t)-C$ and constant continuation thereafter.

Set $w_0=Z-1/m$, $r_1=H-S+1/m$ and
\begin{equation}
 B=\frac1{w_0}\left[\frac1{r_1-w_0}-\frac1{r_1-r_1/4}\right]_+,
 \qquad \delta=10^{-12}\left\lfloor\frac{10^{12}m}{k(R-k)}\right\rfloor .
\end{equation}
At level $H$ retain the triple precisely on the part where
\begin{equation}
                     v+\delta m(Z-z)+B\epsilon>0.
\end{equation}
Indeed the discarded fourth range $(z,Z]$ gives the linear term by Lemma~28.4. The extra residual $\epsilon$ gives at least $B\epsilon$ by integration on $[r_1/4,w_0]$ when nonempty, as in Lemma~28.6. Thus this pointwise piecewise linear expression minorizes the new third value in the stated units. At fixed $z$ the mean of $m\epsilon$ is at least $c_n/36$ for $n=\#\{i:X_i>1/7\}$ and $(c_0,c_1,c_2)=(12,15,23)$, by Lemma~28.7. By convexity of the positive part we may use the lower mean
\begin{equation}
 v'=v+\frac{m c_n[4k-R-5]_+}{108(k-1)(R-k+2)(R+1)}
\end{equation}
rounded down at scale $10^{12}$. Integrating in $z$ and using $xyz\le XYZ$ gives the lower sum per box
\begin{equation}
 \frac4{ijk}\frac{[v'+\delta]_+^2-[v']_+^2}{2\delta}.
\end{equation}
Round the quotient down at scale $10^{12}$ and the final summand down at scale $10^{18}$. A single positive part has been used, even when the two assignment methods succeed on the same interval. The program \texttt{ex.cpp} finds $3\,313\,105$ positive contributions and gives a decrease of at least $.005455972676950132$.

\paragraph{First sizes above $\rho$.}
For $(a,d]\subset(\rho,.203]$ use the eleven consecutive right endpoints of \S30.5, beginning with $a=\rho$. Put $w_d=(1-d)/4$, $A_d=(1+d)/2$. In every case $w_d<\rho$ and $d-a\le .001$. For second sizes through $w_d$, use the construction of \S22.2 at $d$, valid by Lemma~30.2. Its three successive increases $G_2,G_3,G_4$ in the normalized first value are bounded below by the endpoint method of \S22.4, with mesh $1/50000$ at two and three and $1/10000$ at four. For $G_4$ integrate over eight level parts with the lower bound for $D_0$ at the next point of the delay mesh, discarding delays above ten. The bound is valid beyond the delay five used in \S22.4 since $D_0$ is nonincreasing. Copy the retained levels to $x\in(a,d]$ by subtracting $(d-x)/2$ as in \S23.1. Drop the nonnegative slope term in Lemma~23.2. Keep the omitted triples omitted until the next change.

For $V_3$ use Lemma~30.3 on mesh $1/8000$. Require $d+y+3z\ge T_3^+$ at the lower corner, where $T_3^+$ bounds every preceding third level on the box. Thus the previous value is zero throughout. Use the same fourth search with $J=256$ and four level parts. Here $Y\le w_d$ implies $d+2Y\le A_d$, and Lemma~30.3 justifies the same singleton on the smallest fourth interval. At $(d,t_2,t_3)$ use $Z-t_3$ in the linear term and $\epsilon=(Y-t_2)\mathbf1_{\{Y>1/7\}}/2$ in the pointwise test, with $C=Y-t_2+Z-t_3-\epsilon$, hence $(c_0,c_1,c_2)=(0,0,9)$ in the mean. For this change alone transfer the fourth levels by subtracting $d-x$, preserving the residuals.

For $V_4,V_5$ require $d+Y+3Z<A_d$ at the upper corner. These triples were retained throughout and are disjoint from $V_3$. For $V_4$ use Lemma~30.4 on mesh $1/8000$, starting above the old upper level $T_4^+$. For $V_5$ use mesh $1/2400$. Before shifting to $x$ bound every preceding fourth level by $P$ as in Lemma~30.5. Here each selected sum and complementary mass are replaced by lower bounds, and each digit level by an upper bound. Every earlier interval witnessing a level above $A_d$ at any point of the box is contained in the corresponding enlarged interval. The restriction of the first digit to zero or one loses nothing, since $2d>2/7$. The digit cap is automatic at the relevant endpoint whenever the bound exceeds $A_d$. Failure of the upper test at a trial level therefore bounds all earlier levels from above. Retain the upper end of the bisection, including when the $V_4$ grid cuts the box. Use $\max(P,d+Y+Z+W+3V)$ at five, with $W,V$ the fourth and fifth upper sizes. This counts only the additional increase of Lemma~30.6. Both $V_4,V_5$ use up to twelve bisections at four, six level parts for integration and the $.0005$ allowance for the residual. At five the lower derivative bound uses $D_1(u)=u^2\bar f'(u)$ at the next mesh point since $D_1$ is nonincreasing above two. At four and five discard delays above ten. The program \texttt{extra.cpp} rounds contributions down in units of $10^{-16}$.

Write $G=G_2+G_3+G_4$ and $m_x=\min(x,(1-x)/4)$. The remaining second sizes cost at most $(m_x-w_d)/w_d^2+H_1(x)$ by \S23.2 with $B_1$. Thus the lower first value is
\begin{equation}
 P^-(x)=G+V_3+V_4+V_5-\frac{m_x-w_d}{w_d^2}-H_1(x).
\end{equation}
Split at $1/5$ and use 32 equal chords on each piece. Bound the logarithms in $H_1$ from above as in \S23.3, keeping odd terms through degree 19 and a geometric remainder. All endpoint lower bounds are positive. Lemma~23.3 gives a decrease of at least $2(v-u)(P^-(u)+P^-(v))/v$ on each chord $[u,v]$. Rounding down at scale $10^{14}$, \texttt{chord.py} gives $.00611187495717$. This accounts for the entire new first range. For an independent
check, split each logarithm of a product into two logarithms. For
each argument $t$ set $v=1-1/t\in[0,1/10]$. Use
\begin{equation}
 0\le\log t-\sum_{j=1}^{27}v^j/j\le v^{28}/(28(1-v)).
\end{equation}
In \texttt{chord\_check.py} the two rational endpoints give the same
integer floor for each of the 384 chord contributions.

\enlargethispage{17pt}

\end{document}